\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{permutation-snarks}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{permutation-snarks}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\definecolor{matchdouble}{RGB}{107,47,132}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}
\declaretheorem[name=Problem,numbered=no]{problemnn}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{permutation-snarks}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{permutation-snarks}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{permutation-snarks}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{permutation-snarks}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@CS10\endcsname{%
  Miroslav Chladn\'y and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/304}{\emph{Factorisation of snarks}}.
  Electron. J. Combin. \textbf{17}(1) (2010), R32.}
\expandafter\def\csname paper@FV09\endcsname{%
  Jean-Luc Fouquet and Jean-Marie Vanherpe.
  \href{https://arxiv.org/abs/0904.1296}{\emph{On the perfect matching index of bridgeless cubic graphs}}.
  Preprint, arXiv:0904.1296 (2009).}
\expandafter\def\csname paper@GZ18\endcsname{%
  Jan Goedgebeur and Carol T. Zamfirescu.
  \href{https://doi.org/10.26493/1855-3974.1176.9b7}{\emph{On hypohamiltonian snarks and a theorem of Fiorini}}.
  Ars Math. Contemp. \textbf{14}(2) (2018), 227--249.}
\expandafter\def\csname paper@KMNS24\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/12333}{\emph{Cubic graphs with colouring defect 3}}.
  Electron. J. Combin. \textbf{31}(2) (2024), P2.6.}
\expandafter\def\csname paper@KMNS25\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1002/jgt.23231}{\emph{Berge's conjecture for cubic graphs with small colouring defect}}.
  J.~Graph Theory \textbf{109}(3) (2025), 387--396.}
\expandafter\def\csname paper@KMNS26\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.26493/1855-3974.3291.a20}{\emph{Regular colouring defect of a cubic graph and the conjectures of Fan--Raspaud and Fulkerson}}.
  Ars Math. Contemp. \textbf{26}(2) (2026), P2.02.}
\expandafter\def\csname paper@MRS22\endcsname{%
  J\'an Maz\'ak, Jozef Rajn\'ik and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/10917}{\emph{Morphology of small snarks}}.
  Electron. J. Combin. \textbf{29}(4) (2022), P4.30.}
\expandafter\def\csname paper@MS19\endcsname{%
  Edita M\'a\v{c}ajov\'a and Martin \v{S}koviera.
  \href{https://www.iam.fmph.uniba.sk/amuc/ojs/index.php/amuc/article/view/1313}{\emph{Permutation snarks of order $2\pmod 8$}}.
  Acta Math. Univ. Comenian. \textbf{88}(3) (2019), 929--934.}
\expandafter\def\csname paper@MS25\endcsname{%
  Edita M\'a\v{c}ajov\'a and Martin \v{S}koviera.
  \href{https://doi.org/10.1016/j.procs.2025.10.294}{\emph{Are there any permutation snarks on $6\pmod 8$ vertices?}}
  Procedia Comput. Sci. \textbf{273} (2025), 163--168.}
\expandafter\def\csname paper@S98\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1016/S0012-365X(97)00255-0}{\emph{Classifications and characterizations of snarks}}.
  Discrete Math. \textbf{188}(1--3) (1998), 183--203.}
\expandafter\def\csname paper@S15\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.21798}{\emph{1-factor and cycle covers of cubic graphs}}.
  J.~Graph Theory \textbf{78}(3) (2015), 195--206.}
\expandafter\def\csname paper@U26\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2610.00370}{\emph{Graph Puzzles IV.1-preview: Factorisations of hypohamiltonian and permutation snarks}}.
  Hexagon preprint 2610.00370 (2026).}
\expandafter\def\csname paper@U26H\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.00727}{\emph{Graph Puzzles IV.3-preview: Unrealisable colour sets of cubic 6-poles and non-removable hexagons in snarks}}.
  Hexagon preprint 2612.00727 (2026).}
\expandafter\def\csname paper@U26M\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.00832}{\emph{Graph Puzzles IV.2-preview: Four perfect matchings for snarks with a $2$-circuit $2$-factor}}.
  Hexagon preprint 2612.00832 (2026).}
\expandafter\def\csname paper@U26O\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04263}{\emph{Graph Puzzles III.3-preview: Oriented five-cycle double covers of snarks with colouring defect three}}.
  Hexagon preprint 2612.04263 (2026).}
\title[Graph Puzzles IV.4-preview: Permutation snarks of defects 4 and 5]{Graph Puzzles IV.4-preview: Hypohamiltonian permutation snarks of colouring defects 4 and 5}
\author{Nikolay Ulyanov + AI-Slop}
\date{26 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.4-preview: Hypohamiltonian permutation snarks of colouring defects 4 and 5},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\newcommand{\df}{\operatorname{df}}
\newcommand{\HH}{H^{\circ}}

\newcommand{\bb}{\{1,2,3\}}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
The colouring defect of a cubic graph is the least number of edges
left uncovered by three perfect matchings, and three perfect
matchings that attain it are optimal. Steffen conjectured that every
hypohamiltonian snark has colouring defect $3$. Karab\'a\v{s},
M\'a\v{c}ajov\'a, Nedela and \v{S}koviera conjectured the same for
every critical snark and for every bicritical snark. Their
double-core conjecture makes two assertions about a critical snark:
each of the two perfect matchings of every $6$-cycle is the set of
edges left uncovered by an optimal triple, and every optimal triple
belongs to a Fulkerson cover. We disprove these four conjectures, the
last in both of its assertions, and with them the two optimal-array
double-core conjectures, which assert the last property for
permutation snarks and for hypohamiltonian snarks. For each colouring defect $d\in\{4,5\}$
and each cyclic edge-connectivity $k\in\{4,5\}$ we construct an
infinite family of hypohamiltonian permutation snarks of girth $5$
with no $6$-cycle that have these two parameters, and an infinite
family of such snarks with an optimal triple that belongs to no
Fulkerson cover. The first four families have orders $58+24t$ and
$130+96t$ for defect $4$ and orders $90+40t$ and $194+144t$ for
defect $5$, where $t\geq0$. The assertion on $6$-cycles fails for a
cyclically $5$-edge-connected bicritical snark of order $38$, the
least possible order. We conjecture that every critical snark
and every permutation snark has colouring defect at most $5$ and an
optimal triple with empty common intersection, and that in a
permutation snark of colouring defect $3$ every optimal triple
belongs to a Fulkerson cover.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}
\narrowmeasure

For each colouring defect $d\in\{4,5\}$ and each cyclic
edge-connectivity $k\in\{4,5\}$ we construct an infinite family of
hypohamiltonian permutation snarks with these two parameters
(\Cref{thm:family}), and an infinite family of such snarks in which
three perfect matchings attain the colouring defect and belong to no
Fulkerson cover (\Cref{thm:onesided}). The first result refutes three
conjectures according to which every hypohamiltonian snark, every
critical snark and every bicritical snark has colouring defect $3$.
The second disproves the double-core conjecture of Karab\'a\v{s},
M\'a\v{c}ajov\'a, Nedela and \v{S}koviera for critical snarks, and
the two optimal-array double-core conjectures for permutation snarks
and for hypohamiltonian snarks (\Cref{cor:doublecore}). The
double-core conjecture also makes an assertion about the $6$-cycles
of a critical snark, and this assertion fails for a bicritical snark
of order $38$ (\Cref{thm:order38}). All these conjectures are stated
below.

A \emph{snark} is a cyclically $4$-edge-connected cubic graph of
girth at least $5$ that has no proper $3$-edge-colouring. We write
$\lambda_c(G)$ for the cyclic edge-connectivity of a cubic graph $G$,
the least number of edges in a \emph{cycle-separating} edge-cut, one
whose deletion leaves at least two components that contain cycles.

Let $G$ be a bridgeless cubic graph. A \emph{$3$-array} of $G$, or simply an
\emph{array}, is a triple $(M_1,M_2,M_3)$ of perfect matchings of $G$,
not necessarily distinct; two arrays that differ only in the order of
their members are regarded as equal. An edge is \emph{uncovered},
\emph{simply covered}, \emph{doubly covered} or \emph{triply
covered} by the array when it lies in none, one, two or three of its
members, and the
\emph{core} of the array is the subgraph of $G$ induced by the edges
that are not simply covered. The \emph{colouring defect} of $G$, or
simply its \emph{defect}, is
\[
 \df(G)=\min_{M_1,M_2,M_3}
 \bigl|E(G)\setminus(M_1\cup M_2\cup M_3)\bigr|,
\]
and an array that attains the minimum is \emph{optimal}. This invariant was
introduced by Steffen~\bothcite{S15} under the notation $\mu_3(G)$.
The name and the terminology are those of Karab\'a\v{s},
M\'a\v{c}ajov\'a, Nedela and \v{S}koviera~\bothcite{KMNS24} in their
study of cubic graphs of defect $3$. A cubic graph has defect $0$
precisely when it is $3$-edge-colourable. Every snark has defect at
least $3$ \citep[Corollary~2.5]{S15}, and in a snark of defect $3$
the core of every optimal array is a $6$-cycle
\citep[Theorem~3.3]{KMNS24}. We call a cycle of length $5$, $6$, $8$
or $10$ a pentagon, hexagon, octagon or decagon, and a graph without
hexagons \emph{hexagon-free}.

Three conjectures predict defect $3$ for whole classes of snarks.
A graph is \emph{hypohamiltonian} if it has no Hamiltonian cycle
while each of its vertex-deleted subgraphs has one. A snark is
\emph{critical} if the deletion of the two ends of any edge leaves a
$3$-edge-colourable graph, and \emph{bicritical} if the deletion of
any two distinct vertices does. Every bicritical snark is critical,
and by Theorem~4.13 of Steffen~\bothcite{S98} every hypohamiltonian
snark is bicritical.

\begin{conjecturenn}[Steffen {\citep[Conjecture~4.1]{S15}}]
Every hypohamiltonian snark has colouring defect $3$.
\end{conjecturenn}

\begin{conjecturenn}[Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and \v{S}koviera {\citep[Conjecture~7.4]{KMNS24}}]
Every critical snark has colouring defect $3$.
\end{conjecturenn}

\begin{conjecturenn}[Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and \v{S}koviera {\citep[Conjecture~7.6]{KMNS24}}]
Every bicritical snark has colouring defect $3$.
\end{conjecturenn}

\Needspace{4\baselineskip}
The third conjecture is stated in~\citep{KMNS24} for irreducible
snarks; by a theorem of Nedela and \v{S}koviera,
quoted by Chladn\'y and \v{S}koviera~\bothcite{CS10} as their
Theorem~2.3, the irreducible snarks are precisely the bicritical ones.
Goedgebeur and Zamfirescu~\bothcite{GZ18} found no counterexample to
the first conjecture
among the hypohamiltonian snarks with at most $36$ vertices, nor
among those with at most $44$ vertices that are dot products of two
hypohamiltonian snarks \citep[Observations~4.2 and~4.4]{GZ18}; the
dot product is recalled in Section~\ref{sec:block}. The other two
were supported by computations on snarks of order at most $36$
\citep[Section~7]{KMNS24}. Since hypohamiltonian snarks are bicritical
and bicritical snarks are critical, a single hypohamiltonian snark of
defect greater than $3$ refutes all three conjectures; these
implications are recorded in \citep[Section~7]{KMNS24}. In~\citep{KMNS24} the word snark has
the wider sense of a $2$-connected cubic graph without a proper
$3$-edge-colouring. The conjectures are the same in both senses,
because a critical snark in the wider sense is cyclically
$4$-edge-connected and has girth at least $5$
\citep[Proposition~2.4]{CS10}.

A \emph{permutation snark} is a snark with a
$2$-factor that consists of two induced cycles, as in the
paper~\bothcite{MS19} of M\'a\v{c}ajov\'a and \v{S}koviera. Every
cubic graph with such a
$2$-factor and without a proper $3$-edge-colouring is a snark
\citep[Section~1]{MS19}. A snark of girth $5$ has cyclic
edge-connectivity $4$ or $5$, and we obtain both defects $4$ and $5$
for each of these two values.

\begin{theorem}\label{thm:main}
There is a hypohamiltonian permutation snark $G$ on $58$ vertices
with girth $5$, cyclic edge-connectivity $4$, no $6$-cycle, and
$\df(G)=4$.
\end{theorem}

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:family}
For every integer $t\geq0$ there are hypohamiltonian permutation
snarks of girth $5$ with no $6$-cycle that have
\begin{enumerate}
\item order $58+24t$, cyclic edge-connectivity $4$ and colouring
defect $4$;
\item order $90+40t$, cyclic edge-connectivity $4$ and colouring
defect $5$;
\item order $130+96t$, cyclic edge-connectivity $5$ and colouring
defect $4$;
\item order $194+144t$, cyclic edge-connectivity $5$ and colouring
defect $5$.
\end{enumerate}
For $t=0$ the snark in (i) may be taken to be the snark $G$ of
Theorem~\ref{thm:main}.
\end{theorem}

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:examples}
For each order $n$ in the table there is a hypohamiltonian
permutation snark $X_n$ of girth $5$ with no $6$-cycle and with the
indicated cyclic edge-connectivity $\lambda_c$ and colouring defect.
\begin{center}
\normalfont
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$n$ & $82$ & $90$ & $114$ & $130$ & $154$ & $194$ & $226$\\
\midrule
$\lambda_c(X_n)$ & $4$ & $4$ & $4$ & $5$ & $5$ & $5$ & $5$\\
$\df(X_n)$ & $4$ & $5$ & $5$ & $4$ & $4$ & $5$ & $5$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\Needspace{5\baselineskip}
The snarks $X_{90}$, $X_{130}$ and $X_{194}$ are the members with
$t=0$ of the last three families of Theorem~\ref{thm:family}. The
snarks $X_{130}$, $X_{194}$ and $X_{226}$ arise from a construction
of Maz\'ak, Rajn\'ik and \v{S}koviera~\bothcite{MRS22} that joins
four copies of a $5$-pole.

A \emph{Fulkerson cover} of a cubic graph is a family of six perfect
matchings that together contain every edge exactly twice, and a
$3$-array \emph{extends} to a Fulkerson cover if its three members
belong to one. A hexagon of a snark is \emph{double-core} if it is the
core of two optimal $3$-arrays with disjoint sets of uncovered edges
\citep[Section~3]{KMNS24}; the six members of two such arrays form a
Fulkerson cover.

\begin{conjecturenn}[Double-core conjecture; Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and \v{S}koviera {\citep[Conjecture~7.5]{KMNS24}}]
In a critical snark, every hexagon is double-core. In particular,
every optimal $3$-array of perfect matchings extends to a Fulkerson
cover.
\end{conjecturenn}

In a snark of defect $3$ the core of every optimal array is a hexagon,
so for critical snarks of defect $3$ the second assertion of the
conjecture follows from the first. The second assertion is meaningful
for snarks of every defect. We consider two variants of it, one for
each class to which all our examples of defect $4$ or $5$ belong.

\begin{conjecturenn}[Optimal-array double-core conjectures]
Every optimal $3$-array of a permutation snark extends to a Fulkerson
cover. Every optimal $3$-array of a hypohamiltonian snark extends to
a Fulkerson cover.
\end{conjecturenn}

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:onesided}
For every integer $t\geq0$ there are hypohamiltonian permutation
snarks of girth $5$ with no $6$-cycle, each with an optimal $3$-array
that extends to no Fulkerson cover, that have
\begin{enumerate}
\item order $82+24t$, cyclic edge-connectivity $4$ and colouring
defect $4$;
\item order $90+40t$, cyclic edge-connectivity $4$ and colouring
defect $5$;
\item order $154+96t$, cyclic edge-connectivity $5$ and colouring
defect $4$;
\item order $194+144t$, cyclic edge-connectivity $5$ and colouring
defect $5$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:order38}
There is a cyclically $5$-edge-connected bicritical snark of order
$38$ and colouring defect $3$ with a hexagon that is the core of
optimal $3$-arrays, all of which leave the same three edges of the
hexagon uncovered. In particular, this hexagon is not double-core,
and these arrays extend to no Fulkerson cover.
\end{theorem}

\enlargethispage{-\baselineskip}
\begin{corollary}\label{cor:doublecore}
Both assertions of the double-core conjecture are false, and so are
both optimal-array double-core conjectures. For each $d\in\{4,5\}$
and each $k\in\{4,5\}$, the second assertion of the double-core
conjecture and both optimal-array double-core conjectures fail for
infinitely many hypohamiltonian permutation snarks of colouring
defect $d$ and cyclic edge-connectivity $k$.
\end{corollary}

\begin{proof}
The snarks of Theorem~\ref{thm:onesided} are permutation snarks and
hypohamiltonian snarks, and they are critical, because every
hypohamiltonian snark is. Each of them has an optimal $3$-array that
extends to no Fulkerson cover. This contradicts the second assertion
of the double-core conjecture and both optimal-array double-core
conjectures. The snark of Theorem~\ref{thm:order38} is bicritical and
therefore critical, and one of its hexagons is not double-core,
contrary to the first assertion.
\end{proof}

According to \citep[Remark~7.3]{KMNS24}, every $6$-cycle of a
critical snark of order at most $36$ is a double-core hexagon. The
order $38$ in Theorem~\ref{thm:order38} is therefore the least order
of a critical snark with a hexagon that is not double-core.

\Needspace{5\baselineskip}
An array extends to a Fulkerson cover precisely when it has a
complementary array, in the sense introduced by Karab\'a\v{s},
M\'a\v{c}ajov\'a, Nedela and \v{S}koviera in~\bothcite{KMNS26} and
recalled in Section~\ref{sec:completion}. When the core of an array is
a cycle, a complementary array has the same core, and the uncovered
and the doubly covered edges of the cycle change places. Each snark of
Theorem~\ref{thm:onesided} contains an octagon or a decagon that is
the core of optimal arrays, all of which leave the same edges of the
cycle uncovered. Every optimal array of $G$ and of $X_{130}$ does
extend to a Fulkerson cover (Proposition~\ref{prop:completion}).

The snarks of Theorem~\ref{thm:onesided} are hexagon-free, so the
first assertion of the double-core conjecture says nothing about
them, and the snark of Theorem~\ref{thm:order38} is neither
hypohamiltonian nor a permutation snark. By Corollary~1.5 of the
preprint~\bothcite{U26H} on cubic $6$-poles, the critical snarks that
contain a hexagon are precisely the critical snarks of defect $3$,
and each hexagon of such a snark is the core of an optimal $3$-array.
By Theorem~\ref{thm:order38}, a second optimal array with the same
core and with the other three edges of the hexagon uncovered need not
exist. For permutation snarks the statement of the corollary holds
without the hypothesis of criticality: a permutation snark has
colouring defect $3$ if and only if it contains a hexagon, and each
of its hexagons is the core of an optimal $3$-array
(Proposition~\ref{prop:permhex}). We conjecture that in a permutation
snark the second optimal array always exists.

\begin{conjecturenn}[Permutation hexagon double-core conjecture]
In a permutation snark of colouring defect $3$, every hexagon is
double-core.
\end{conjecturenn}

By Proposition~\ref{prop:permhex} and the criterion of
Section~\ref{sec:completion}, this conjecture is equivalent to the
statement that every optimal $3$-array of a permutation snark of
colouring defect $3$ extends to a Fulkerson cover. It is thus the
case of defect $3$ of the optimal-array double-core conjecture for
permutation snarks, whose cases of defect $4$ and of defect $5$ fail
by Corollary~\ref{cor:doublecore}.

We now outline the proofs. The snark $G$ of Theorem~\ref{thm:main} is
a dot product $H\cdot(H\cdot P)$ of the Petersen graph $P$ and two
copies of a permutation snark $H$ of order $26$. The graph $H$ has two
edges $e$ and $f$, one on each cycle of its $2$-factor, such that
every $6$-cycle of $H$ contains $e$ or $f$ and such that, after the
deletion of both edges, the ends of $e$ are at distance $3$ from the
ends of $f$. A dot product that removes $e$ and $f$ from $H$ then
creates no $6$-cycle. Hence $G$ has no $6$-cycle, and $\df(G)\ge4$
by the theorem of Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and
\v{S}koviera quoted above; for a critical snark the absence of
$6$-cycles is also necessary for defect greater than $3$, by
Corollary~1.5 of~\citep{U26H}. A $3$-array whose core is an
$8$-cycle gives $\df(G)\le4$, and a variant of the criterion of Goedgebeur and
Zamfirescu for hypohamiltonian dot products
\citep[Theorem~2.3]{GZ18} shows that $G$ is hypohamiltonian. The four
uncovered edges of the array lie in one copy of $H-\{e,f\}$, and the
array extends across the dot product of $H$ with any hypohamiltonian
snark; iterating the product gives the first family of
Theorem~\ref{thm:family}. All composition factors of the snarks of
this family, in the sense of~\citep{CS10}, are Petersen graphs
(Corollary~\ref{cor:petersen-factors}). Factorisation stays within
our class: by Corollary~1.3 of the preprint~\bothcite{U26} on
factorisations, the members of all factorisation chains of a
hypohamiltonian permutation snark are again hypohamiltonian
permutation snarks.

For defect $5$ we have to exclude $3$-arrays with four uncovered
edges; the core of such an array would be an $8$-cycle. The snarks
$X_n$ of defect $5$ are assembled from Petersen graphs by dot
products and by the construction of~\citep{MRS22}, and every
$8$-cycle of such a snark lies within what remains of a single
Petersen graph.
We prove that a core contained in one building
block of either construction is also the core of a $3$-array of the
snark from which the block was cut (Lemma~\ref{lem:project}). Applied
step by step, the lemma would turn a $3$-array of $X_n$ with four
uncovered edges into a $3$-array of the Petersen graph with four
uncovered edges, and there is none. The same lemma is used in
Section~\ref{sec:opposite} to exclude Fulkerson covers.

The remaining families arise from two operations that enlarge a snark
around a part which is left intact. The first is the dot product with
a fixed left factor: the snark $H$ for defect $4$, and for defect $5$
one of the two factors of $X_{90}$. The second replaces one of the
four $5$-poles of $X_{130}$ or of $X_{194}$ by a $5$-pole cut from
the snark obtained in the previous step; it preserves cyclic
edge-connectivity $5$ (Lemma~\ref{lem:cyc5}) and hypohamiltonicity
(Lemma~\ref{lem:hyposub}). Under both operations a subgraph of the
intact part is the core of a $3$-array of the new snark precisely when
it is the core of a $3$-array of the old one, with the same labels on
its edges (Corollaries~\ref{cor:rightshore} and~\ref{cor:inner}).
An optimal array whose core is a cycle and has no complementary array
therefore persists through a whole family. Such arrays exist in
$X_{90}$ and $X_{194}$, where the core is a decagon, and in the
snarks $X_{82}$ and $X_{154}$ of defect $4$, where it is an octagon;
these four snarks are the first members of the families of
Theorem~\ref{thm:onesided}.

Sections~\ref{sec:block}--\ref{sec:hypo} prove
Theorem~\ref{thm:main}, and Section~\ref{sec:iteration} constructs
the first family of Theorem~\ref{thm:family}.
Sections~\ref{sec:new} and~\ref{sec:verification} prove
Theorem~\ref{thm:examples}. Section~\ref{sec:opposite} determines
which optimal arrays of the snarks $G$ and $X_n$ extend to Fulkerson
covers and proves Theorem~\ref{thm:order38}.
Section~\ref{sec:families} proves
Theorems~\ref{thm:family} and~\ref{thm:onesided}.
Section~\ref{sec:questions} states three further conjectures, among
them the bound $5$ for the colouring defect of critical and of
permutation snarks, and contains a remark on covers by perfect
matchings.
Appendix~\ref{app:paths} lists the Hamiltonian paths and cycles of $H$ used in
Section~\ref{sec:hypo}, and Appendix~\ref{app:arrays} enumerates the
optimal arrays of $G$. The accompanying Python programs reproduce
the calculations for $H$ and $G$ (\texttt{verify\_graphs.py} and
\texttt{verify\_optimal\_arrays.py}), for the five constructions
of Section~\ref{sec:new} (\texttt{verify\_constructions.py}), for
$X_{82}$, $X_{154}$ and the families of Section~\ref{sec:families}
(\texttt{verify\_families.py}), and for the snark of order $38$
(\texttt{verify\_order38.py}).

\section{A permutation snark of order 26}\label{sec:block}
\narrowmeasure

We first fix the terminology for permutation $2$-factors and dot
products. A $2$-factor of a cubic graph that consists of two induced
cycles is a \emph{permutation $2$-factor}. Its two cycles are the
\emph{rims}. The remaining edges form a perfect matching between the
rims and are the \emph{spokes}.

When vertices or edges are deleted from a cubic graph, some vertices
of the remaining graph have degree less than $3$, and we regard each
missing edge at such a vertex as a \emph{dangling edge} attached to
it. A graph with $k$ dangling edges is a \emph{$k$-pole}, and a
proper $3$-edge-colouring of a $k$-pole colours its dangling edges as
well. By the Parity Lemma \citep[Lemma~2.1]{CS10}, the number of
dangling edges of each colour then has the parity of $k$.

Let $A$ and $B$ be cubic graphs of girth at least $4$. Choose
independent edges $ab$ and $cd$ of $A$ and an edge $xy$ of $B$, and
let $a',b'$ be the other two neighbours of $x$ and $c',d'$ those of
$y$. The \emph{dot product} $A\cdot B$ is formed from the $4$-poles
$A-\{ab,cd\}$ and $B-\{x,y\}$ by adding the four \emph{joining edges}
$aa'$, $bb'$, $cc'$ and $dd'$. The two $4$-poles are the \emph{shores}
of the product, and $\{a,b\}$, $\{c,d\}$, $\{a',b'\}$, $\{c',d'\}$
are their \emph{boundary pairs}. As in~\citep{CS10} we call $A$ the
\emph{left factor} and $B$ the \emph{right factor}. The notation
$A\cdot B$ suppresses the choice of the edges and of the order within
each boundary pair, which we specify in each instance.

If $A$ and $B$ are snarks, then $A\cdot B$ is a snark
\citep[Section~2]{CS10}. Both shores contain cycles, so the joining
edges form a cycle-separating edge-cut and $\lambda_c(A\cdot B)=4$.
In every proper $3$-edge-colouring of the left shore both boundary
pairs carry the same two distinct colours, and in every proper
$3$-edge-colouring of the right shore each boundary pair is
monochromatic \citep[Section~3]{CS10}. We shall use this in
Section~\ref{sec:project}.

Suppose in addition that $A$ and $B$ have permutation $2$-factors,
that $ab$ and $cd$ lie on different rims of $A$, and that $xy$ is a
spoke of $B$. Then $A\cdot B$ is a permutation snark
\citep[Theorem~2.1]{MS19}: the deletion of $x$ and $y$ turns the rims
of $B$ into two paths, and each path closes one of the rims of $A$,
opened at $ab$ or at $cd$, to an induced cycle.

We now define the snark $H$. Its vertices are $a_i$ and $b_i$ with
$i\in\mathbb Z_{13}$, and its edges are
\[
 a_i a_{i+1},\qquad b_i b_{i+1},\qquad a_i b_{\pi(i)},
\]
where $\pi$ is the following permutation of $\mathbb Z_{13}$.
\begin{center}
\setlength{\tabcolsep}{3.1pt}
\begin{tabular}{c*{13}{r}}
\toprule
$i$&$0$&$1$&$2$&$3$&$4$&$5$&$6$&$7$&$8$&$9$&$10$&$11$&$12$\\
$\pi(i)$&$5$&$11$&$9$&$12$&$10$&$0$&$7$&$1$&$8$&$2$&$4$&$6$&$3$\\
\bottomrule
\end{tabular}
\end{center}
The cycles $a_0a_1\cdots a_{12}$ and $b_0b_1\cdots b_{12}$ are
induced, so they are the rims of a permutation $2$-factor of $H$,
with spokes $a_ib_{\pi(i)}$. We distinguish the edges
\[
 e=a_{11}a_{12},\qquad f=b_{10}b_{11},
\]
one on each rim, and write
\[
 \alpha=a_{11},\quad\beta=a_{12},\quad
 \gamma=b_{10},\quad\delta=b_{11},\qquad
 \HH=H-\{e,f\}.
\]
Figure~\hyperlink{gp:fig:H}{1} shows $H$ with these vertex labels.

\begin{figure*}[htbp]
\hypertarget{gp:fig:H}{}%
\centering
\begin{tikzpicture}[x=11.8mm,y=11.8mm,line cap=round,line join=round,vertex/.style={circle,fill=black,inner sep=1.35pt}]
\useasboundingbox (-6.6,-1.9) rectangle (6.6,2.5);
\coordinate (h0) at (-4.20000,1.28000);
\coordinate (h4) at (-5.14400,0.64000);
\coordinate (h21) at (-6.08800,0.00000);
\coordinate (h20) at (-5.14400,-0.64000);
\coordinate (h25) at (-4.20000,-1.28000);
\coordinate (h24) at (-3.25600,-0.64000);
\coordinate (h23) at (-2.31200,0.00000);
\coordinate (h22) at (-3.25600,0.64000);
\coordinate (h12) at (4.20000,1.28000);
\coordinate (h13) at (5.14400,0.64000);
\coordinate (h11) at (6.08800,0.00000);
\coordinate (h10) at (5.14400,-0.64000);
\coordinate (h16) at (4.20000,-1.28000);
\coordinate (h17) at (3.25600,-0.64000);
\coordinate (h14) at (2.31200,0.00000);
\coordinate (h15) at (3.25600,0.64000);
\coordinate (h3) at (0.00000,1.55000);
\coordinate (h5) at (0.00000,0.72000);
\coordinate (h1) at (-0.42321,-0.58249);
\coordinate (h6) at (-0.91107,-1.25398);
\coordinate (h7) at (-1.47414,0.47898);
\coordinate (h2) at (-0.68476,0.22249);
\coordinate (h9) at (0.68476,0.22249);
\coordinate (h8) at (1.47414,0.47898);
\coordinate (h18) at (0.91107,-1.25398);
\coordinate (h19) at (0.42321,-0.58249);
\draw[line width=.6pt,black](h0) -- (h4);
\draw[line width=.6pt,black](h0) .. controls (-2.1,2.85) and (2.1,2.85) .. (h12);
\draw[line width=.6pt,black](h0) -- (h22);
\draw[line width=.6pt,black](h1) -- (h5);
\draw[line width=.6pt,black](h1) -- (h6);
\draw[line width=.6pt,black](h1) -- (h14);
\draw[line width=.6pt,black](h2) -- (h7);
\draw[line width=.6pt,black](h2) -- (h9);
\draw[line width=.6pt,black](h21) .. controls (-6.15,-2.40) and (-1.70,-2.35) .. (h2);
\draw[line width=.6pt,black](h3) -- (h5);
\draw[line width=.6pt,black](h3) -- (h7);
\draw[line width=.6pt,black](h3) -- (h8);
\draw[line width=.6pt,black](h4) -- (h21);
\draw[line width=.6pt,black](h4) -- (h24);
\draw[line width=.6pt,black](h5) -- (h19);
\draw[line width=.6pt,black](h6) -- (h7);
\draw[line width=.6pt,black](h16) .. controls (3.5,-1.65) and (2.4,-1.65) .. (h6);
\draw[line width=.6pt,black](h8) -- (h9);
\draw[line width=.6pt,black](h8) -- (h18);
\draw[line width=.6pt,black](h11) .. controls (6.15,-2.40) and (1.70,-2.35) .. (h9);
\draw[line width=.6pt,black](h10) -- (h11);
\draw[line width=1.5pt,matchtwo](h10) -- (h15);
\draw[line width=.6pt,black](h10) -- (h16);
\draw[line width=.6pt,black](h11) -- (h13);
\draw[line width=.6pt,black](h12) -- (h13);
\draw[line width=.6pt,black](h12) -- (h15);
\draw[line width=.6pt,black](h13) -- (h17);
\draw[line width=.6pt,black](h14) -- (h15);
\draw[line width=.6pt,black](h14) -- (h17);
\draw[line width=.6pt,black](h16) -- (h17);
\draw[line width=.6pt,black](h18) -- (h19);
\draw[line width=.6pt,black](h25) .. controls (-3.5,-1.65) and (-2.4,-1.65) .. (h18);
\draw[line width=.6pt,black](h19) -- (h23);
\draw[line width=.6pt,black](h20) -- (h21);
\draw[line width=1.5pt,matchtwo](h20) -- (h22);
\draw[line width=.6pt,black](h20) -- (h25);
\draw[line width=.6pt,black](h22) -- (h23);
\draw[line width=.6pt,black](h23) -- (h24);
\draw[line width=.6pt,black](h24) -- (h25);
\draw[line width=.6pt,gray!60,dashed](h2) -- (h19);
\draw[line width=.6pt,gray!60,dashed](h1) -- (h9);
\draw[line width=.6pt,gray!60,dashed](h6) -- (h18);
\node[vertex] at (h0) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h0)+(90.00:0.24)$) {$ a_{0} $};
\node[vertex] at (h4) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h4)+(145.86:0.24)$) {$ b_{5} $};
\node[vertex] at (h21) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h21)+(180.00:0.24)$) {$ b_{6} $};
\node[vertex] at (h20) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h20)+(-145.86:0.24)$) {$ a_{11} $};
\node[vertex] at (h25) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h25)+(-90.00:0.24)$) {$ a_{10} $};
\node[vertex] at (h24) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h24)+(-34.14:0.24)$) {$ b_{4} $};
\node[vertex] at (h23) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h23)+(0.00:0.24)$) {$ b_{3} $};
\node[vertex] at (h22) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h22)+(34.14:0.24)$) {$ a_{12} $};
\node[vertex] at (h12) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h12)+(90.00:0.24)$) {$ a_{1} $};
\node[vertex] at (h13) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h13)+(34.14:0.24)$) {$ a_{2} $};
\node[vertex] at (h11) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h11)+(0.00:0.24)$) {$ b_{9} $};
\node[vertex] at (h10) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h10)+(-34.14:0.24)$) {$ b_{10} $};
\node[vertex] at (h16) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h16)+(-90.00:0.24)$) {$ a_{4} $};
\node[vertex] at (h17) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h17)+(-145.86:0.24)$) {$ a_{3} $};
\node[vertex] at (h14) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h14)+(180.00:0.24)$) {$ b_{12} $};
\node[vertex] at (h15) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h15)+(145.86:0.24)$) {$ b_{11} $};
\node[vertex] at (h3) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h3)+(90.00:0.24)$) {$ a_{7} $};
\node[vertex] at (h5) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h5)+(270.00:0.24)$) {$ b_{1} $};
\node[vertex] at (h1) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h1)+(54.00:0.24)$) {$ b_{0} $};
\node[vertex] at (h6) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h6)+(-126.00:0.24)$) {$ a_{5} $};
\node[vertex] at (h7) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h7)+(162.00:0.24)$) {$ a_{6} $};
\node[vertex] at (h2) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h2)+(342.00:0.24)$) {$ b_{7} $};
\node[vertex] at (h9) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h9)+(198.00:0.24)$) {$ b_{8} $};
\node[vertex] at (h8) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h8)+(18.00:0.24)$) {$ a_{8} $};
\node[vertex] at (h18) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h18)+(-54.00:0.24)$) {$ a_{9} $};
\node[vertex] at (h19) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h19)+(126.00:0.24)$) {$ b_{2} $};
\end{tikzpicture}
\caption{The graph $H$, drawn as three Petersen pieces. Orange edges are $e,f$; dashed edges complete the middle piece after reversing the two dot products.}
\end{figure*}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:H}{}\fi

The drawing is arranged to show how $H$ is built from three Petersen
graphs. The eight vertices on its left induce a copy of the right
shore $P-\{x,y\}$ of a dot product with the Petersen graph $P$:
joining a new vertex $x$ to $a_0$ and $a_{10}$, a new vertex $y$ to
$b_6$ and $b_3$, and $x$ to $y$ gives $P$. The four edges $a_0a_1$,
$a_{10}a_9$, $b_6b_7$ and $b_3b_2$ leave this set of eight vertices.
Hence $H$ is a dot product whose right factor is $P$ and whose left
factor is obtained from $H$ by deleting the eight vertices and adding
the edges $a_1a_9$ and $b_7b_2$. In this left factor the eight
vertices on the right of the drawing play the same role. The table
records both steps: the piece removed, its boundary pairs, and the
two edges added on the other shore.
\begin{center}
\small
\begin{tabular}{lll}
\toprule
Piece removed&Boundary pairs&Edges restoring the other shore\\
\midrule
Left&$\{a_0,a_{10}\},\ \{b_6,b_3\}$
 &$a_1a_9,\ b_7b_2$\\
Right&$\{b_9,b_{12}\},\ \{a_1,a_4\}$
 &$b_0b_8,\ a_5a_9$\\
\bottomrule
\end{tabular}
\end{center}
After the second step ten vertices remain, and they form the Petersen
graph; its edges $b_7b_2$, $b_0b_8$ and $a_5a_9$, which are absent
from $H$, are dashed in Figure~\hyperlink{gp:fig:H}{1}. Thus $H$ is
an iterated dot product of three Petersen graphs. In particular $H$
is a snark, and therefore a permutation snark.

For sets $X$ and $Y$ of vertices of a graph $F$ we write $d_F(X,Y)$
for the least distance in $F$ between a vertex of $X$ and a vertex of
$Y$.

\begin{lemma}\label{lem:Hhex}
The graph $H$ has exactly six $6$-cycles. Three of them contain $e$
and the other three contain $f$. Consequently $\HH$ is hexagon-free.
Moreover,
\[
 d_{\HH}(\{\alpha,\beta\},\{\gamma,\delta\})=3.
\]
\end{lemma}

\begin{proof}
A cycle of $H$ other than a rim contains an even, positive number of
spokes, and two consecutive spokes on it are separated by at least
one rim edge. A cycle with four or more spokes therefore has length
at least $8$, and the rims have length $13$. Hence a $6$-cycle
consists of two spokes $a_ib_{\pi(i)}$ and $a_jb_{\pi(j)}$, a path of
length $p$ from $a_i$ to $a_j$ on the first rim and a path of length
$q$ from $b_{\pi(i)}$ to $b_{\pi(j)}$ on the second, where $p+q=4$.
The pairs $\{i,j\}$ for which the cyclic distances $p$ between $i$
and $j$ and $q$ between $\pi(i)$ and $\pi(j)$ add up to $4$ are the
six in the following table. Its last column names the distinguished
edge that lies on one of the two rim paths.
\begin{center}
\begin{tabular}{rrrrrc}
\toprule
$i$&$j$&$\pi(i)$&$\pi(j)$&$(p,q)$&Edge on the cycle\\
\midrule
$0$&$10$&$5$&$4$&$(3,1)$&$e$\\
$1$&$4$&$11$&$10$&$(3,1)$&$f$\\
$2$&$3$&$9$&$12$&$(1,3)$&$f$\\
$4$&$5$&$10$&$0$&$(1,3)$&$f$\\
$9$&$12$&$2$&$3$&$(3,1)$&$e$\\
$11$&$12$&$6$&$3$&$(1,3)$&$e$\\
\bottomrule
\end{tabular}
\end{center}
Each of the six cycles contains exactly one of $e$ and $f$, so none
survives in $\HH$.

In $\HH$ the neighbours of $\alpha$ and $\beta$ are
$a_{10},b_6,a_0,b_3$, and those of $\gamma$ and $\delta$ are
$b_9,a_4,b_{12},a_1$. These two sets of four vertices are disjoint,
and neither contains any of $\alpha,\beta,\gamma,\delta$, so the
distance in question is at least $3$. The path $\beta a_0a_1\delta$
has length $3$.
\end{proof}

We also record the pentagon $a_0b_5b_4b_3a_{12}a_0$ of $H$. It
contains neither $e$ nor $f$ and therefore survives in every dot
product that removes $e$ and $f$ from $H$.

\section{The snark of order 58}\label{sec:construction}
\narrowmeasure

Write the Petersen graph $P$ as
\[
 V(P)=\{u_i,v_i:i\in\mathbb Z_5\},\qquad
 E(P)=\{u_iu_{i+1},\ v_iv_{i+2},\ u_iv_i:i\in\mathbb Z_5\}.
\]
The cycles $u_0u_1u_2u_3u_4$ and $v_0v_2v_4v_1v_3$ are the rims of a
permutation $2$-factor of $P$ with spokes $u_iv_i$. We form two dot
products whose left factor is a copy of $H$ with $e$ and $f$ removed.
The first is $K=H\cdot P$, in which $u_2$ and $v_2$ are deleted from
$P$ and the joining edges are
\[
 \alpha u_3,\quad\beta u_1,\quad\gamma v_4,\quad\delta v_0.
\]
The second is $G=H\cdot K$, in which $u_0$ and $v_0$ are deleted from
$K$. Here we mark the vertices of the copy of $H$ already present in
$K$ by primes, so that $\delta'$ is a neighbour of $v_0$ in $K$, and
the joining edges are
\[
 \alpha u_4,\quad\beta u_1,\quad\gamma v_3,\quad\delta\delta'.
\]
The graph $G$ thus consists of two copies of $\HH$, the six vertices
$u_1,u_3,u_4,v_1,v_3,v_4$ that remain of $P$, and seven joining
edges: the four of the second product and the edges $\alpha'u_3$,
$\beta'u_1$ and $\gamma'v_4$ of the first. We call $\HH$ the
\emph{unprimed block}, the copy $(H')^\circ$ the \emph{primed block},
and the subgraph induced by the six vertices of $P$ the
\emph{Petersen fragment}. Figure~\hyperlink{gp:fig:G}{2} shows how
these pieces are joined; the labels on its edges are explained in
Section~\ref{sec:defect}.

\begin{figure}[htbp]
\hypertarget{gp:fig:G}{}%
\centering
\begin{tikzpicture}[x=9.4mm,y=10mm,line cap=round,line join=round,
  vertex/.style={circle,fill=black,inner sep=1.35pt},
  num/.style={fill=white,inner sep=1.1pt,font=\scriptsize},
  one/.style={draw=matchone,line width=1.1pt},
  two/.style={draw=matchtwo,line width=1.1pt},
  three/.style={draw=matchthree,line width=1.1pt},
  over/.style={preaction={draw=white,line width=3pt}}]
\draw[rounded corners=4pt,fill=black!4,draw=black!55,line width=.6pt] (-6.6,-2.65) rectangle (-3.9,2.65);
\draw[rounded corners=4pt,fill=black!4,draw=black!55,line width=.6pt] (3.9,-2.65) rectangle (6.6,2.65);
\node at (-5.9,.25) {$H^\circ$};
\node at (5.9,.25) {$(H')^\circ$};
\coordinate (d) at (-4.2,2.25);  \coordinate (dd) at (4.2,2.25);
\coordinate (b) at (-4.2,1.25);  \coordinate (bb) at (4.2,1.25);
\coordinate (g) at (-4.2,-.75);  \coordinate (gg) at (4.2,-.75);
\coordinate (a) at (-4.2,-2.25); \coordinate (aa) at (4.2,-2.25);
\coordinate (u1) at (0,1.25);    \coordinate (v1) at (0,.15);
\coordinate (v3) at (-1.45,-.75);\coordinate (v4) at (1.45,-.75);
\coordinate (u4) at (-1.45,-2.25);\coordinate (u3) at (1.45,-2.25);
\draw[three] (d) -- (dd) node[num,midway] {$3$};
\draw[two] (b) -- (u1) node[num,midway] {$2$};
\draw[three] (bb) -- (u1) node[num,midway] {$3$};
\draw[three] (g) -- (v3) node[num,midway] {$3$};
\draw[two] (gg) -- (v4) node[num,midway] {$2$};
\draw[two] (a) -- (u4) node[num,midway] {$2$};
\draw[two] (aa) -- (u3) node[num,midway] {$2$};
\draw[one] (u1) -- (v1) node[num,midway] {$1$};
\draw[two] (v1) -- (v3) node[num,midway] {$2$};
\draw[three] (v1) -- (v4) node[num,midway] {$3$};
\draw[one] (v3) -- (u3) node[num,pos=.25] {$1$};
\draw[one,over] (v4) -- (u4) node[num,pos=.25] {$1$};
\draw[three] (u4) -- (u3) node[num,midway] {$3$};
\foreach \p in {d,dd,b,bb,g,gg,a,aa,u1,v1,v3,v4,u3,u4} \node[vertex] at (\p) {};
\node[font=\scriptsize,left=2pt] at (d) {$\delta=b_{11}$};
\node[font=\scriptsize,left=2pt] at (b) {$\beta=a_{12}$};
\node[font=\scriptsize,left=2pt] at (g) {$\gamma=b_{10}$};
\node[font=\scriptsize,left=2pt] at (a) {$\alpha=a_{11}$};
\node[font=\scriptsize,right=2pt] at (dd) {$\delta'=b_{11}'$};
\node[font=\scriptsize,right=2pt] at (bb) {$\beta'=a_{12}'$};
\node[font=\scriptsize,right=2pt] at (gg) {$\gamma'=b_{10}'$};
\node[font=\scriptsize,right=2pt] at (aa) {$\alpha'=a_{11}'$};
\node[font=\scriptsize,above=2pt] at (u1) {$u_1$};
\node[font=\scriptsize,below=3pt] at (v1) {$v_1$};
\node[font=\scriptsize,above=2pt] at (v3) {$v_3$};
\node[font=\scriptsize,above=2pt] at (v4) {$v_4$};
\node[font=\scriptsize,below=2pt] at (u4) {$u_4$};
\node[font=\scriptsize,below=2pt] at (u3) {$u_3$};
\end{tikzpicture}
\caption{The $58$-vertex snark $G=H\cdot(H\cdot P)$. The boxes are the two blocks, drawn with the vertices at which the joining edges are attached. The Petersen fragment is in the middle. The label of an edge names the matching $M_i$ that contains it.}
\end{figure}
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:G}{}\fi

In both products the edges $e$ and $f$ lie on different rims of the
left factor and the deleted vertices are the ends of a spoke of the
right factor. By Section~\ref{sec:block}, $K$ and $G$ are permutation
snarks with $\lambda_c(K)=\lambda_c(G)=4$. Their rims are as follows.
The paths $u_3u_4u_0u_1$ and $v_4v_1v_3v_0$ that remain of the rims
of $P$ close the two rims of $H'$, opened at $e$ and $f$, to cycles of
length $17$, and $u_0v_0$ is a spoke of $K$. The deletion of $u_0$
and $v_0$ leaves two paths with $16$ vertices, which the opened rims
of $H$ close to cycles of length $29$. The order of $G$ is
$26+34-2=58$. Its girth is $5$, since the pentagon
$a_0b_5b_4b_3a_{12}a_0$ lies in the unprimed block.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:crossing}
Let $A$ and $B$ be simple cubic graphs of girth at least $5$, and
let $A\cdot B$ be a dot product in which the edges $ab$ and $cd$ are
removed from $A$. If
$d_{A-\{ab,cd\}}(\{a,b\},\{c,d\})\geq3$, then every $6$-cycle of
$A\cdot B$ is contained in one of the two shores.
\end{lemma}

\begin{proof}
We use the notation of Section~\ref{sec:block}. A cycle that meets
both shores contains two or four joining edges. If it contains all
four, it also contains four paths of length at least $1$, two in
each shore, and its length is at least $8$. Suppose that it contains
exactly two joining edges. If these are $aa'$ and $bb'$, the cycle
contains a path from $a$ to $b$ in the left shore, which has length
at least $4$ because $A$ has girth at least $5$, and a path from
$a'$ to $b'$ of length at least $1$ in the right shore; its length is
at least $7$. The same holds for $cc'$ and $dd'$. In the remaining
case the two joining edges meet different boundary pairs, say they
are $aa'$ and $cc'$. The path from $a$ to $c$ in the left shore has
length at least $3$ by hypothesis. The path from $a'$ to $c'$ in the
right shore has length at least $2$, since an edge $a'c'$ would lie
on the $4$-cycle $a'xyc'$ of $B$. Again the length is at least $7$.
\end{proof}

\begin{proposition}\label{prop:nohex}
The graph $G$ is hexagon-free.
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:Hhex} and~\ref{lem:crossing}, every $6$-cycle
of $K$ lies in the right shore $P-\{u_2,v_2\}$. This graph consists
of the $8$-cycle
\[
 u_1v_1v_4u_4u_3v_3v_0u_0u_1
\]
and the two chords $u_0u_4$ and $v_1v_3$, each of which joins two
opposite vertices of the $8$-cycle. A cycle through exactly one chord
is a pentagon. The ends of the chords divide the $8$-cycle into four
paths of length $2$, and a cycle through both chords contains two
opposite ones of these paths. This gives exactly two $6$-cycles,
\[
 u_0u_1v_1v_3u_3u_4u_0,\qquad
 u_0v_0v_3v_1v_4u_4u_0.
\]
Both pass through $u_0$. Hence $K-\{u_0,v_0\}$ is hexagon-free.
By Lemmas~\ref{lem:Hhex} and~\ref{lem:crossing} again, every
$6$-cycle of $G=H\cdot K$ lies in $\HH$ or in $K-\{u_0,v_0\}$, and
neither of these graphs contains one.
\end{proof}

\section{Three perfect matchings with an octagonal core}\label{sec:defect}
\narrowmeasure

A snark of defect $3$ contains a hexagon
\citep[Theorem~3.3]{KMNS24}, so Proposition~\ref{prop:nohex}
gives $\df(G)\geq4$.

For the reverse inequality we describe a $3$-array
$\mathcal M=(M_1,M_2,M_3)$ of $G$ with four uncovered edges.
Figures~\hyperlink{gp:fig:G}{2} and~\hyperlink{gp:fig:matchings}{3}
label every edge of $G$ with the set of indices $i$ for which the
edge belongs to $M_i$: Figure~\hyperlink{gp:fig:matchings}{3} shows
the two blocks, and Figure~\hyperlink{gp:fig:G}{2} the joining edges
and the Petersen fragment. A label $i$ stands for the set $\{i\}$ and
is called a \emph{singleton label}, a label $ij$ stands for
$\{i,j\}$, and the dashed edges labelled $\varnothing$ are uncovered.
Edges with the singleton labels $1$, $2$ and $3$ are drawn in blue,
orange and green. The small label printed beside each of
$\alpha,\beta,\gamma,\delta$ and their primed copies in
Figure~\hyperlink{gp:fig:matchings}{3} is the label of the joining
edge at that vertex. In the two figures every index of $\bb$ occurs in
exactly one of the three labels at each vertex of $G$. The edges
whose labels contain $i$ therefore form a perfect matching $M_i$.

\begin{figure*}[!ht]
\hypertarget{gp:fig:matchings}{}%
\centering
\begin{tikzpicture}[x=11.8mm,y=11.8mm,line cap=round,line join=round,vertex/.style={circle,fill=black,inner sep=1.35pt}]
\useasboundingbox (-6.6,-1.9) rectangle (6.6,2.65);
\coordinate (h0) at (-4.20000,1.28000);
\coordinate (h4) at (-5.14400,0.64000);
\coordinate (h21) at (-6.08800,0.00000);
\coordinate (h20) at (-5.14400,-0.64000);
\coordinate (h25) at (-4.20000,-1.28000);
\coordinate (h24) at (-3.25600,-0.64000);
\coordinate (h23) at (-2.31200,0.00000);
\coordinate (h22) at (-3.25600,0.64000);
\coordinate (h12) at (4.20000,1.28000);
\coordinate (h13) at (5.14400,0.64000);
\coordinate (h11) at (6.08800,0.00000);
\coordinate (h10) at (5.14400,-0.64000);
\coordinate (h16) at (4.20000,-1.28000);
\coordinate (h17) at (3.25600,-0.64000);
\coordinate (h14) at (2.31200,0.00000);
\coordinate (h15) at (3.25600,0.64000);
\coordinate (h3) at (0.00000,1.55000);
\coordinate (h5) at (0.00000,0.72000);
\coordinate (h1) at (-0.42321,-0.58249);
\coordinate (h6) at (-0.91107,-1.25398);
\coordinate (h7) at (-1.47414,0.47898);
\coordinate (h2) at (-0.68476,0.22249);
\coordinate (h9) at (0.68476,0.22249);
\coordinate (h8) at (1.47414,0.47898);
\coordinate (h18) at (0.91107,-1.25398);
\coordinate (h19) at (0.42321,-0.58249);
\draw[line width=1.7pt,matchdouble,preaction={draw=white,line width=3pt}](h0) -- (h4) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 12 $};
\draw[line width=1pt,gray!75,dashed](h0) .. controls (-2.1,2.85) and (2.1,2.85) .. (h12) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ \varnothing $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h0) -- (h22) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h1) -- (h5) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h1) -- (h6) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h1) -- (h14) node[pos=.72,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h2) -- (h7) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1pt,gray!75,dashed](h2) -- (h9) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ \varnothing $};
\draw[line width=1.7pt,matchdouble,preaction={draw=white,line width=3pt}](h21) .. controls (-6.15,-2.40) and (-1.70,-2.35) .. (h2) node[pos=.33,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 23 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h3) -- (h5) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h3) -- (h7) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h3) -- (h8) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1pt,gray!75,dashed](h4) -- (h21) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ \varnothing $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h4) -- (h24) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h5) -- (h19) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h6) -- (h7) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h16) .. controls (3.5,-1.65) and (2.4,-1.65) .. (h6) node[pos=.65,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h8) -- (h9) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h8) -- (h18) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.7pt,matchdouble,preaction={draw=white,line width=3pt}](h11) .. controls (6.15,-2.40) and (1.70,-2.35) .. (h9) node[pos=.33,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 23 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h10) -- (h11) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h10) -- (h16) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1pt,gray!75,dashed](h11) -- (h13) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ \varnothing $};
\draw[line width=1.7pt,matchdouble,preaction={draw=white,line width=3pt}](h12) -- (h13) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 13 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h12) -- (h15) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h13) -- (h17) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h14) -- (h15) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h14) -- (h17) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h16) -- (h17) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h18) -- (h19) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h25) .. controls (-3.5,-1.65) and (-2.4,-1.65) .. (h18) node[pos=.65,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h19) -- (h23) node[pos=.72,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h20) -- (h21) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h20) -- (h25) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h22) -- (h23) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h23) -- (h24) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h24) -- (h25) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo] (h20) -- (-5.1440,-1.2000) node[pos=.55,fill=white,inner sep=1pt,font=\scriptsize]{$ 2 $};
\draw[line width=1.1pt,matchtwo] (h22) -- (-3.2560,1.2000) node[pos=.55,fill=white,inner sep=1pt,font=\scriptsize]{$ 2 $};
\draw[line width=1.1pt,matchthree] (h10) -- (5.1440,-1.2000) node[pos=.55,fill=white,inner sep=1pt,font=\scriptsize]{$ 3 $};
\draw[line width=1.1pt,matchthree] (h15) -- (3.2560,1.2000) node[pos=.55,fill=white,inner sep=1pt,font=\scriptsize]{$ 3 $};
\node[vertex] at (h0) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h0)+(90.00:0.24)$) {$ a_{0} $};
\node[vertex] at (h4) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h4)+(145.86:0.24)$) {$ b_{5} $};
\node[vertex] at (h21) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h21)+(180.00:0.24)$) {$ b_{6} $};
\node[vertex] at (h20) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h20)+(-168:0.33)$) {$ a_{11} $};
\node[vertex] at (h25) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h25)+(-90.00:0.24)$) {$ a_{10} $};
\node[vertex] at (h24) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h24)+(-34.14:0.24)$) {$ b_{4} $};
\node[vertex] at (h23) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h23)+(0.00:0.24)$) {$ b_{3} $};
\node[vertex] at (h22) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h22)+(12:0.33)$) {$ a_{12} $};
\node[vertex] at (h12) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h12)+(90.00:0.24)$) {$ a_{1} $};
\node[vertex] at (h13) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h13)+(34.14:0.24)$) {$ a_{2} $};
\node[vertex] at (h11) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h11)+(0.00:0.24)$) {$ b_{9} $};
\node[vertex] at (h10) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h10)+(-12:0.33)$) {$ b_{10} $};
\node[vertex] at (h16) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h16)+(-90.00:0.24)$) {$ a_{4} $};
\node[vertex] at (h17) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h17)+(-145.86:0.24)$) {$ a_{3} $};
\node[vertex] at (h14) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h14)+(180.00:0.24)$) {$ b_{12} $};
\node[vertex] at (h15) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h15)+(168:0.33)$) {$ b_{11} $};
\node[vertex] at (h3) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h3)+(90.00:0.24)$) {$ a_{7} $};
\node[vertex] at (h5) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h5)+(270.00:0.24)$) {$ b_{1} $};
\node[vertex] at (h1) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h1)+(54.00:0.24)$) {$ b_{0} $};
\node[vertex] at (h6) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h6)+(-126.00:0.24)$) {$ a_{5} $};
\node[vertex] at (h7) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h7)+(162.00:0.24)$) {$ a_{6} $};
\node[vertex] at (h2) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h2)+(342.00:0.24)$) {$ b_{7} $};
\node[vertex] at (h9) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h9)+(198.00:0.24)$) {$ b_{8} $};
\node[vertex] at (h8) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h8)+(18.00:0.24)$) {$ a_{8} $};
\node[vertex] at (h18) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h18)+(-54.00:0.24)$) {$ a_{9} $};
\node[vertex] at (h19) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h19)+(126.00:0.24)$) {$ b_{2} $};
\end{tikzpicture}
\par\smallskip
{\small (a) The unprimed block $H^{\circ}$}
\par\vspace{8mm}
\begin{tikzpicture}[x=11.8mm,y=11.8mm,line cap=round,line join=round,vertex/.style={circle,fill=black,inner sep=1.35pt}]
\useasboundingbox (-6.6,-1.9) rectangle (6.6,2.65);
\coordinate (h0) at (-4.20000,1.28000);
\coordinate (h4) at (-5.14400,0.64000);
\coordinate (h21) at (-6.08800,0.00000);
\coordinate (h20) at (-5.14400,-0.64000);
\coordinate (h25) at (-4.20000,-1.28000);
\coordinate (h24) at (-3.25600,-0.64000);
\coordinate (h23) at (-2.31200,0.00000);
\coordinate (h22) at (-3.25600,0.64000);
\coordinate (h12) at (4.20000,1.28000);
\coordinate (h13) at (5.14400,0.64000);
\coordinate (h11) at (6.08800,0.00000);
\coordinate (h10) at (5.14400,-0.64000);
\coordinate (h16) at (4.20000,-1.28000);
\coordinate (h17) at (3.25600,-0.64000);
\coordinate (h14) at (2.31200,0.00000);
\coordinate (h15) at (3.25600,0.64000);
\coordinate (h3) at (0.00000,1.55000);
\coordinate (h5) at (0.00000,0.72000);
\coordinate (h1) at (-0.42321,-0.58249);
\coordinate (h6) at (-0.91107,-1.25398);
\coordinate (h7) at (-1.47414,0.47898);
\coordinate (h2) at (-0.68476,0.22249);
\coordinate (h9) at (0.68476,0.22249);
\coordinate (h8) at (1.47414,0.47898);
\coordinate (h18) at (0.91107,-1.25398);
\coordinate (h19) at (0.42321,-0.58249);
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h0) -- (h4) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h0) .. controls (-2.1,2.85) and (2.1,2.85) .. (h12) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h0) -- (h22) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h1) -- (h5) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h1) -- (h6) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h1) -- (h14) node[pos=.72,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h2) -- (h7) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h2) -- (h9) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h21) .. controls (-6.15,-2.40) and (-1.70,-2.35) .. (h2) node[pos=.33,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h3) -- (h5) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h3) -- (h7) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h3) -- (h8) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h4) -- (h21) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h4) -- (h24) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h5) -- (h19) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h6) -- (h7) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h16) .. controls (3.5,-1.65) and (2.4,-1.65) .. (h6) node[pos=.65,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h8) -- (h9) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h8) -- (h18) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h11) .. controls (6.15,-2.40) and (1.70,-2.35) .. (h9) node[pos=.33,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h10) -- (h11) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h10) -- (h16) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h11) -- (h13) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h12) -- (h13) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h12) -- (h15) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h13) -- (h17) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h14) -- (h15) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h14) -- (h17) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h16) -- (h17) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h18) -- (h19) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h25) .. controls (-3.5,-1.65) and (-2.4,-1.65) .. (h18) node[pos=.65,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h19) -- (h23) node[pos=.72,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h20) -- (h21) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h20) -- (h25) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchone,preaction={draw=white,line width=2.4pt}](h22) -- (h23) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 1 $};
\draw[line width=1.1pt,matchthree,preaction={draw=white,line width=2.4pt}](h23) -- (h24) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 3 $};
\draw[line width=1.1pt,matchtwo,preaction={draw=white,line width=2.4pt}](h24) -- (h25) node[pos=.50,fill=white,inner sep=1.1pt,font=\scriptsize] {$ 2 $};
\draw[line width=1.1pt,matchtwo] (h20) -- (-5.1440,-1.2000) node[pos=.55,fill=white,inner sep=1pt,font=\scriptsize]{$ 2 $};
\draw[line width=1.1pt,matchthree] (h22) -- (-3.2560,1.2000) node[pos=.55,fill=white,inner sep=1pt,font=\scriptsize]{$ 3 $};
\draw[line width=1.1pt,matchtwo] (h10) -- (5.1440,-1.2000) node[pos=.55,fill=white,inner sep=1pt,font=\scriptsize]{$ 2 $};
\draw[line width=1.1pt,matchthree] (h15) -- (3.2560,1.2000) node[pos=.55,fill=white,inner sep=1pt,font=\scriptsize]{$ 3 $};
\node[vertex] at (h0) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h0)+(90.00:0.24)$) {$ a_{0}' $};
\node[vertex] at (h4) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h4)+(145.86:0.24)$) {$ b_{5}' $};
\node[vertex] at (h21) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h21)+(180.00:0.24)$) {$ b_{6}' $};
\node[vertex] at (h20) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h20)+(-168:0.33)$) {$ a_{11}' $};
\node[vertex] at (h25) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h25)+(-90.00:0.24)$) {$ a_{10}' $};
\node[vertex] at (h24) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h24)+(-34.14:0.24)$) {$ b_{4}' $};
\node[vertex] at (h23) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h23)+(0.00:0.24)$) {$ b_{3}' $};
\node[vertex] at (h22) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h22)+(12:0.33)$) {$ a_{12}' $};
\node[vertex] at (h12) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h12)+(90.00:0.24)$) {$ a_{1}' $};
\node[vertex] at (h13) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h13)+(34.14:0.24)$) {$ a_{2}' $};
\node[vertex] at (h11) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h11)+(0.00:0.24)$) {$ b_{9}' $};
\node[vertex] at (h10) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h10)+(-12:0.33)$) {$ b_{10}' $};
\node[vertex] at (h16) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h16)+(-90.00:0.24)$) {$ a_{4}' $};
\node[vertex] at (h17) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h17)+(-145.86:0.24)$) {$ a_{3}' $};
\node[vertex] at (h14) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h14)+(180.00:0.24)$) {$ b_{12}' $};
\node[vertex] at (h15) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h15)+(168:0.33)$) {$ b_{11}' $};
\node[vertex] at (h3) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h3)+(90.00:0.24)$) {$ a_{7}' $};
\node[vertex] at (h5) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h5)+(270.00:0.24)$) {$ b_{1}' $};
\node[vertex] at (h1) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h1)+(54.00:0.24)$) {$ b_{0}' $};
\node[vertex] at (h6) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h6)+(-126.00:0.24)$) {$ a_{5}' $};
\node[vertex] at (h7) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h7)+(162.00:0.24)$) {$ a_{6}' $};
\node[vertex] at (h2) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h2)+(342.00:0.24)$) {$ b_{7}' $};
\node[vertex] at (h9) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h9)+(198.00:0.24)$) {$ b_{8}' $};
\node[vertex] at (h8) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h8)+(18.00:0.24)$) {$ a_{8}' $};
\node[vertex] at (h18) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h18)+(-54.00:0.24)$) {$ a_{9}' $};
\node[vertex] at (h19) {};
\node[font=\scriptsize,fill=white,inner sep=.25pt,anchor=center] at ($(h19)+(126.00:0.24)$) {$ b_{2}' $};
\end{tikzpicture}
\par\smallskip
{\small (b) The primed block $(H')^{\circ}$}
\caption{The matching labels in both blocks of $G$. Each vertex is incident with each index once. The four dashed edges in the unprimed block are uncovered.}
\end{figure*}
\ifnum\value{figure}=3\relax\else
  \PackageError{graph-puzzles}{Check references to fig:matchings}{}\fi

The uncovered edges are the four dashed edges of the
octagon
\[
             a_0b_5b_6b_7b_8b_9a_2a_1a_0
\]
in the unprimed block.
The other four edges of the octagon are doubly covered, and every
edge of $G$ outside the octagon is simply covered.
Consequently $|E(G)\setminus(M_1\cup M_2\cup M_3)|=4$, and
\[
                         \df(G)=4.
\]
The core of the optimal array $\mathcal M$ is the octagon, shown with
its labels in Figure~\hyperlink{gp:fig:core}{4}(a).

\begin{figure}[htbp]
\hypertarget{gp:fig:core}{}%
\centering
\begin{minipage}{.47\linewidth}
\centering
\begin{tikzpicture}[x=12mm,y=12mm,line cap=round]
\coordinate (c0) at (0.00000,1.50000);
\coordinate (c1) at (-1.06066,1.06066);
\coordinate (c2) at (-1.50000,0.00000);
\coordinate (c3) at (-1.06066,-1.06066);
\coordinate (c4) at (-0.00000,-1.50000);
\coordinate (c5) at (1.06066,-1.06066);
\coordinate (c6) at (1.50000,-0.00000);
\coordinate (c7) at (1.06066,1.06066);
\draw[matchdouble,line width=1.7pt] (c0) -- (c1) node[midway,fill=white,inner sep=1pt,font=\small]{$ 12 $};
\draw[gray!75,dashed,line width=.9pt] (c1) -- (c2) node[midway,fill=white,inner sep=1pt,font=\small]{$ \varnothing $};
\draw[matchdouble,line width=1.7pt] (c2) -- (c3) node[midway,fill=white,inner sep=1pt,font=\small]{$ 23 $};
\draw[gray!75,dashed,line width=.9pt] (c3) -- (c4) node[midway,fill=white,inner sep=1pt,font=\small]{$ \varnothing $};
\draw[matchdouble,line width=1.7pt] (c4) -- (c5) node[midway,fill=white,inner sep=1pt,font=\small]{$ 23 $};
\draw[gray!75,dashed,line width=.9pt] (c5) -- (c6) node[midway,fill=white,inner sep=1pt,font=\small]{$ \varnothing $};
\draw[matchdouble,line width=1.7pt] (c6) -- (c7) node[midway,fill=white,inner sep=1pt,font=\small]{$ 13 $};
\draw[gray!75,dashed,line width=.9pt] (c7) -- (c0) node[midway,fill=white,inner sep=1pt,font=\small]{$ \varnothing $};
\draw[matchthree,line width=.8pt] (c0) -- (0.00000,2.10000) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 3 $};
\node[circle,fill=black,inner sep=1.35pt] at (c0) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (-0.37424,1.76067) {$ a_{0} $};
\draw[matchthree,line width=.8pt] (c1) -- (-1.48492,1.48492) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 3 $};
\node[circle,fill=black,inner sep=1.35pt] at (c1) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (-1.50961,0.98035) {$ b_{5} $};
\draw[matchone,line width=.8pt] (c2) -- (-2.10000,0.00000) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 1 $};
\node[circle,fill=black,inner sep=1.35pt] at (c2) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (-1.76067,-0.37424) {$ b_{6} $};
\draw[matchone,line width=.8pt] (c3) -- (-1.48492,-1.48492) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 1 $};
\node[circle,fill=black,inner sep=1.35pt] at (c3) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (-0.98035,-1.50961) {$ b_{7} $};
\draw[matchone,line width=.8pt] (c4) -- (-0.00000,-2.10000) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 1 $};
\node[circle,fill=black,inner sep=1.35pt] at (c4) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (0.37424,-1.76067) {$ b_{8} $};
\draw[matchone,line width=.8pt] (c5) -- (1.48492,-1.48492) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 1 $};
\node[circle,fill=black,inner sep=1.35pt] at (c5) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (1.50961,-0.98035) {$ b_{9} $};
\draw[matchtwo,line width=.8pt] (c6) -- (2.10000,-0.00000) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 2 $};
\node[circle,fill=black,inner sep=1.35pt] at (c6) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (1.76067,0.37424) {$ a_{2} $};
\draw[matchtwo,line width=.8pt] (c7) -- (1.48492,1.48492) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 2 $};
\node[circle,fill=black,inner sep=1.35pt] at (c7) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (0.98035,1.50961) {$ a_{1} $};
\end{tikzpicture}
\par\smallskip {\small (a) The displayed array $\mathcal M$}
\end{minipage}
\hfill
\begin{minipage}{.47\linewidth}
\centering
\begin{tikzpicture}[x=12mm,y=12mm,line cap=round]
\coordinate (c0) at (0.00000,1.50000);
\coordinate (c1) at (-1.06066,1.06066);
\coordinate (c2) at (-1.50000,0.00000);
\coordinate (c3) at (-1.06066,-1.06066);
\coordinate (c4) at (-0.00000,-1.50000);
\coordinate (c5) at (1.06066,-1.06066);
\coordinate (c6) at (1.50000,-0.00000);
\coordinate (c7) at (1.06066,1.06066);
\draw[gray!75,dashed,line width=.9pt] (c0) -- (c1) node[midway,fill=white,inner sep=1pt,font=\small]{$ \varnothing $};
\draw[matchdouble,line width=1.7pt] (c1) -- (c2) node[midway,fill=white,inner sep=1pt,font=\small]{$ 12 $};
\draw[gray!75,dashed,line width=.9pt] (c2) -- (c3) node[midway,fill=white,inner sep=1pt,font=\small]{$ \varnothing $};
\draw[matchdouble,line width=1.7pt] (c3) -- (c4) node[midway,fill=white,inner sep=1pt,font=\small]{$ 23 $};
\draw[gray!75,dashed,line width=.9pt] (c4) -- (c5) node[midway,fill=white,inner sep=1pt,font=\small]{$ \varnothing $};
\draw[matchdouble,line width=1.7pt] (c5) -- (c6) node[midway,fill=white,inner sep=1pt,font=\small]{$ 13 $};
\draw[gray!75,dashed,line width=.9pt] (c6) -- (c7) node[midway,fill=white,inner sep=1pt,font=\small]{$ \varnothing $};
\draw[matchdouble,line width=1.7pt] (c7) -- (c0) node[midway,fill=white,inner sep=1pt,font=\small]{$ 23 $};
\draw[matchone,line width=.8pt] (c0) -- (0.00000,2.10000) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 1 $};
\node[circle,fill=black,inner sep=1.35pt] at (c0) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (-0.37424,1.76067) {$ a_{0} $};
\draw[matchthree,line width=.8pt] (c1) -- (-1.48492,1.48492) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 3 $};
\node[circle,fill=black,inner sep=1.35pt] at (c1) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (-1.50961,0.98035) {$ b_{5} $};
\draw[matchthree,line width=.8pt] (c2) -- (-2.10000,0.00000) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 3 $};
\node[circle,fill=black,inner sep=1.35pt] at (c2) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (-1.76067,-0.37424) {$ b_{6} $};
\draw[matchone,line width=.8pt] (c3) -- (-1.48492,-1.48492) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 1 $};
\node[circle,fill=black,inner sep=1.35pt] at (c3) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (-0.98035,-1.50961) {$ b_{7} $};
\draw[matchone,line width=.8pt] (c4) -- (-0.00000,-2.10000) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 1 $};
\node[circle,fill=black,inner sep=1.35pt] at (c4) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (0.37424,-1.76067) {$ b_{8} $};
\draw[matchtwo,line width=.8pt] (c5) -- (1.48492,-1.48492) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 2 $};
\node[circle,fill=black,inner sep=1.35pt] at (c5) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (1.50961,-0.98035) {$ b_{9} $};
\draw[matchtwo,line width=.8pt] (c6) -- (2.10000,-0.00000) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 2 $};
\node[circle,fill=black,inner sep=1.35pt] at (c6) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (1.76067,0.37424) {$ a_{2} $};
\draw[matchone,line width=.8pt] (c7) -- (1.48492,1.48492) node[pos=.9,fill=white,inner sep=.5pt,font=\scriptsize]{$ 1 $};
\node[circle,fill=black,inner sep=1.35pt] at (c7) {};
\node[font=\scriptsize,fill=white,inner sep=.2pt] at (0.98035,1.50961) {$ a_{1} $};
\end{tikzpicture}
\par\smallskip {\small (b) A complementary array $\mathcal N$}
\end{minipage}
\par\vspace{8mm}
\caption{The octagonal core in two complementary optimal arrays. Four uncovered edges alternate with four doubly covered edges. The outward edges carry singleton labels.}
\end{figure}
\ifnum\value{figure}=4\relax\else
  \PackageError{graph-puzzles}{Check references to fig:core}{}\fi

\subsection{Extension to a Fulkerson cover}\label{sec:completion}

The array $\mathcal M$ extends to a Fulkerson cover. For each $i$,
Table~\hyperlink{gp:tab:switches}{1} lists one or two cycles of the
unprimed block whose edges lie alternately in $M_i$ and outside
$M_i$. Let $\Gamma_i$ be the union of the cycles in row $i$, and put
\[
                         N_i=M_i\mathbin{\triangle}E(\Gamma_i).
\]
Each $N_i$ is a perfect matching. The array
$\mathcal N=(N_1,N_2,N_3)$ doubly covers the four edges of the
octagon that $\mathcal M$ leaves uncovered, leaves uncovered the four
edges that $\mathcal M$ doubly covers, and simply covers every other
edge (Figure~\hyperlink{gp:fig:core}{4}(b)).
Hence $(M_1,M_2,M_3,N_1,N_2,N_3)$ is a Fulkerson cover of $G$.
\adaptivemeasure

All cycles of Table~\hyperlink{gp:tab:switches}{1} lie in $\HH$.
The arrays $\mathcal M$ and $\mathcal N$ therefore agree outside
$\HH$, and in both the dangling edges of $\HH$ have label $2$ at
$\alpha$ and $\beta$ and label $3$ at $\gamma$ and $\delta$. We
return to this point in Section~\ref{sec:iteration}.

\begin{table}[htbp]
\hypertarget{gp:tab:switches}{}%
\raggedright
\fontsize{10}{14}\selectfont
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}cl@{}}
\toprule
$i$ & $M_i$-alternating cycles in $H^\circ$ \\
\midrule
$1$ & $a_{0}\,b_{5}\,b_{6}\,a_{11}\,a_{10}\,b_{4}\,b_{3}\,a_{12}\,a_{0}$ \\
 & $b_{10}\,b_{9}\,a_{2}\,a_{1}\,b_{11}\,b_{12}\,a_{3}\,a_{4}\,b_{10}$ \\
$2$ & $a_{0}\,b_{5}\,b_{6}\,b_{7}\,b_{8}\,b_{9}\,b_{10}\,a_{4}\,a_{5}\,a_{6}\,a_{7}\,a_{8}\,a_{9}\,a_{10}\,b_{4}\,b_{3}\,b_{2}\,b_{1}\,b_{0}\,b_{12}\,b_{11}\,a_{1}\,a_{0}$ \\
$3$ & $a_{0}\,a_{1}\,a_{2}\,b_{9}\,b_{8}\,b_{7}\,b_{6}\,a_{11}\,a_{10}\,a_{9}\,a_{8}\,a_{7}\,a_{6}\,a_{5}\,a_{4}\,a_{3}\,b_{12}\,b_{0}\,b_{1}\,b_{2}\,b_{3}\,a_{12}\,a_{0}$ \\
\bottomrule
\end{tabular}
\par\vspace{8pt}
\caption[][5mm]{The $M_i$-alternating cycles of $H^\circ$ that turn $\mathcal M$ into $\mathcal N$. Vertex labels are those of Figure~\protect\hyperlink{gp:fig:H}{1}.}
\end{table}
\ifnum\value{table}=1\relax\else
  \PackageError{graph-puzzles}{Check references to tab:switches}{}\fi

The relation between $\mathcal M$ and $\mathcal N$ is an instance of
a general one. Consider a $3$-array of a cubic graph whose core is a
single cycle $C$. Both ends of a triply covered edge would have
degree $3$ in the core, so no edge is triply covered, and each vertex
of $C$ is incident with one uncovered and one doubly covered edge of
$C$. The uncovered edges thus form one of the two perfect matchings
of $C$, and we call this matching the \emph{phase} of the array on
$C$. Suppose that two arrays have the same core $C$ and opposite
phases. Every edge outside $C$ is simply covered by both arrays, and
every edge of $C$ is doubly covered by one of them and uncovered by
the other, so the six members of the two arrays form a Fulkerson
cover. Conversely, if an array with core $C$ is contained in a
Fulkerson cover, the other three members of the cover form an array
with core $C$ and the opposite phase. Two arrays related in this way
are \emph{complementary} in the sense of
\citep[Definition~3.3]{KMNS26}, and \citep[Theorem~3.4]{KMNS26}
characterises the cubic graphs with a Fulkerson cover as those with a
pair of complementary arrays. We shall use the criterion in the
following form: \emph{an array whose core is a cycle
extends to a Fulkerson cover if and only if some array has the same
core and the opposite phase}.

A cycle $C$ of a cubic graph is a \emph{one-sided core} if it is the
core of some array and all arrays with core $C$ have the same phase
on $C$. By the criterion, an array whose core is a one-sided core
extends to no Fulkerson cover.

\section{Hypohamiltonicity}\label{sec:hypo}

Goedgebeur and Zamfirescu gave conditions on the left factor under
which a dot product with a hypohamiltonian right factor is
hypohamiltonian \citep[Theorem~2.3]{GZ18}. We use a variant of their
theorem in which the Hamiltonian cycles in condition~(iii) below may
contain both edges removed from the left factor. In return the right
factor is required to have a permutation $2$-factor, and the deleted
edge must be a spoke. Goedgebeur and Zamfirescu indicate a variant of
this kind, without proof, in the discussion that follows their
Problem~4.3.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:hypojoin}
Let $A$ and $B$ be snarks, let $ab$ and $cd$ be independent edges of
$A$, and let $xy$ be a spoke of a permutation $2$-factor of $B$.
Assume the following conditions.
\begin{enumerate}
\item For each of the four pairs $(a,c),(a,d),(b,c),(b,d)$, the graph
$A-\{ab,cd\}$ has a Hamiltonian path joining the two vertices of the
pair.
\item The graph $A-\{ab,cd\}$ has two vertex-disjoint paths, one from
$a$ to $b$ and one from $c$ to $d$, that together contain all
vertices of $A$.
\item For every $v\in V(A)$, the graph $A-v$ has a Hamiltonian
cycle containing $ab$ or $cd$.
\end{enumerate}
If $B$ is hypohamiltonian, then the dot product $A\cdot B$ formed
with these edges is hypohamiltonian.
\end{lemma}

\begin{proof}
Put $A^{\circ}=A-\{ab,cd\}$ and $B^{\circ}=B-\{x,y\}$, and let $a',b'$
be the neighbours of $x$ and $c',d'$ those of $y$ in $B^{\circ}$, so
that the joining edges are $aa'$, $bb'$, $cc'$ and $dd'$. We need
three sets of paths in $B^{\circ}$. First, the deletion of $x$ and
$y$ from the two rims of $B$ leaves two disjoint paths, one from $a'$
to $b'$ and one from $c'$ to $d'$, that together contain all vertices
of $B^{\circ}$; we call them the rim paths. Second, the vertex $x$
has degree $2$ in $B-y$, so a Hamiltonian cycle of $B-y$ passes
through $a'xb'$, and deleting $x$ from it leaves a Hamiltonian path
of $B^{\circ}$ from $a'$ to $b'$. Third, by the same argument with
$x$ and $y$ exchanged, $B^{\circ}$ has a Hamiltonian path from $c'$
to $d'$.

Let $v$ be a vertex of $A$, and let $Z$ be a Hamiltonian cycle of
$A-v$ as in (iii). Suppose first that $Z$ contains exactly one of
$ab$ and $cd$, say $ab$. Then $Z-ab$ is a Hamiltonian path of
$A^{\circ}-v$ from $a$ to $b$. With the edges $aa'$ and $bb'$ and the
Hamiltonian path of $B^{\circ}$ from $a'$ to $b'$ it forms a
Hamiltonian cycle of $(A\cdot B)-v$. Suppose next that $Z$ contains
both $ab$ and $cd$. Then $Z-\{ab,cd\}$ consists of two paths, each of
which joins one of $a,b$ to one of $c,d$. Together with the four
joining edges and the two rim paths they form a Hamiltonian cycle of
$(A\cdot B)-v$.

Now let $v$ be a vertex of $B^{\circ}$, and let $Z$ be a Hamiltonian
cycle of $B-v$. If $Z$ contains $xy$, then $Z-\{x,y\}$ is a path
through all vertices of $B^{\circ}-v$ that joins one of $a',b'$ to
one of $c',d'$, and by (i) a Hamiltonian path of $A^{\circ}$ joins
the two corresponding vertices of $A$. The two paths and two joining
edges form a Hamiltonian cycle of $(A\cdot B)-v$. If $Z$ avoids $xy$,
then it passes through $a'xb'$ and $c'yd'$, and $Z-\{x,y\}$ consists
of two paths, each of which joins one of $a',b'$ to one of $c',d'$.
With the four joining edges and the two paths of (ii) they form a
Hamiltonian cycle of $(A\cdot B)-v$.

Finally, $A\cdot B$ is a snark. A cubic graph with a Hamiltonian
cycle is $3$-edge-colourable, because the cycle has even length and
its complement is a perfect matching. Thus $A\cdot B$ has no
Hamiltonian cycle.
\end{proof}

The proof does not use that the two rims of $B$ are induced: any
$2$-factor of $B$ consisting of two cycles, one through $x$ and the
other through $y$, suffices.

The hypotheses hold for $A=H$ with $ab=e$ and $cd=f$. The two rims of
$H$, opened at $e$ and $f$, are the paths required in (ii).
Table~\hyperlink{gp:tab:crosspaths}{2} in Appendix~\ref{app:paths}
gives a Hamiltonian path of $\HH$ for each of the four pairs in (i).
For (iii), the reflection $\tau$ of Figure~\hyperlink{gp:fig:H}{1}
in its vertical axis is an automorphism of $H$ that exchanges $e$ and
$f$, and it has fourteen orbits on $V(H)$.
Table~\hyperlink{gp:tab:deletioncycles}{3} gives, for one vertex $v$
of each orbit, a Hamiltonian cycle of $H-v$ that contains $e$ or $f$.
The images of these cycles under $\tau$ serve for the remaining
twelve vertices.

The Petersen graph is hypohamiltonian. Lemma~\ref{lem:hypojoin} therefore
applies to $K=H\cdot P$ with the spoke $u_2v_2$ of $P$, and then to
$G=H\cdot K$ with the spoke $u_0v_0$ of $K$. Hence $G$ is
hypohamiltonian.

This completes the proof of Theorem~\ref{thm:main}. Since every
hypohamiltonian snark is bicritical \citep[Theorem~4.13]{S98}, the
snark $G$ is a counterexample to the conjecture of Steffen and to
Conjectures~7.4 and~7.6 of Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela
and \v{S}koviera~\citep{KMNS24}.

\section{An infinite family of defect 4}\label{sec:iteration}

All four uncovered edges of the array $\mathcal M$ lie in the
unprimed block, and the rest of $G$ is simply covered. We show that
the rest of $G$ can be replaced by the right shore of any dot product
with a hypohamiltonian snark.

\begin{lemma}\label{lem:boundarycolour}
Let $B$ be a simple cubic hypohamiltonian graph of girth at least $5$,
let $xy\in E(B)$, and let $i$ and $j$ be two distinct colours. The
$4$-pole $B-\{x,y\}$ has a proper $3$-edge-colouring in which the two
dangling edges at the neighbours of $x$ have colour $i$ and the two
dangling edges at the neighbours of $y$ have colour $j$.
\end{lemma}

\begin{proof}
Let $Z$ be a Hamiltonian cycle of $B-x$. The vertex $y$ has degree $2$
in $B-x$, so $Z$ contains both edges that join $y$ to its remaining
neighbours $c'$ and $d'$, and $Q=Z-y$ is a Hamiltonian path of
$B-\{x,y\}$ from $c'$ to $d'$. The number of its vertices is even.
Colour the edges of $Q$ alternately $1$ and $2$, so that its first
and its last edge have colour $1$, and colour the edges of
$B-\{x,y\}$ outside $Q$ with $3$. Each vertex is incident with at
most one edge outside $Q$, so the colouring is proper.

The remaining neighbours $a'$ and $b'$ of $x$ are distinct from $c'$
and $d'$, because $B$ has no triangle. They are interior vertices of
$Q$ and have degree $2$ in $B-\{x,y\}$, so they are incident with
edges of colours $1$ and $2$. The vertices $c'$ and $d'$ also have
degree $2$ and are incident with edges of colours $1$ and $3$. We
give colour $3$ to the dangling edges at $a'$ and $b'$ and colour $2$
to those at $c'$ and $d'$. A permutation of the colours gives the
required colouring.
\end{proof}

The proof uses the hypothesis on the girth only to exclude triangles.

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:uniformbound}
Let $B$ be a hypohamiltonian snark, and let $H\cdot B$ be a dot
product in which $e$ and $f$ are removed from $H$.
\begin{enumerate}
\item The colouring defect of $H\cdot B$ is at most $4$.
\item If $B$ is a hexagon-free permutation snark
and the two vertices deleted from $B$ are the ends of a spoke, then
$H\cdot B$ is a hexagon-free hypohamiltonian permutation snark of
order $|V(B)|+24$, girth $5$, cyclic edge-connectivity $4$ and
colouring defect $4$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $x$ and $y$ be the vertices deleted from $B$, named so that the
neighbours of $x$ are joined to $\alpha$ and $\beta$. Label the edges
of $\HH$ as in Figure~\hyperlink{gp:fig:matchings}{3}(a): exactly
four of them are uncovered, none is triply covered, and the dangling
edges have label $2$ at $\alpha$ and $\beta$ and label $3$ at
$\gamma$ and $\delta$. By Lemma~\ref{lem:boundarycolour} the right
shore $B-\{x,y\}$ has a proper $3$-edge-colouring with colour $2$ on
the dangling edges at the neighbours of $x$ and colour $3$ on those
at the neighbours of $y$. We use its colours as singleton labels.
The two labellings agree on the joining edges, and every index occurs
in exactly one label at each vertex of $H\cdot B$. The corresponding
$3$-array of $H\cdot B$ leaves exactly four edges uncovered.

(ii) By Section~\ref{sec:block}, $H\cdot B$ is a permutation snark with
$\lambda_c(H\cdot B)=4$, and each of its two rims is composed of a rim
of $H$ and a rim of $B$. By Lemma~\ref{lem:hypojoin}, whose
hypotheses on $H$ were verified in Section~\ref{sec:hypo}, it is
hypohamiltonian. Its order is $26+|V(B)|-2$. The pentagon
$a_0b_5b_4b_3a_{12}a_0$ of $\HH$ shows that the girth is $5$. Both
shores are hexagon-free, and Lemmas~\ref{lem:Hhex}
and~\ref{lem:crossing} show that $H\cdot B$ is hexagon-free. Hence
$\df(H\cdot B)\geq4$, and (i) gives the reverse inequality.
\end{proof}

By Section~\ref{sec:completion} the array constructed in the proof of
(i) extends to a Fulkerson cover of $H\cdot B$: the cycles of
Table~\hyperlink{gp:tab:switches}{1} lie in $\HH$, and switching the
matchings along them gives an array of $H\cdot B$ with the same core
and the opposite phase.

Put $G_0=G$, with the permutation $2$-factor found in
Section~\ref{sec:construction}. For $t\geq0$ choose any spoke of
$G_t$ and define
\[
                         G_{t+1}=H\cdot G_t
\]
as in Proposition~\ref{prop:uniformbound}(ii). By Theorem~\ref{thm:main}
and Proposition~\ref{prop:uniformbound}(ii), every $G_t$ is a hypohamiltonian
permutation snark of order $58+24t$ with girth $5$, cyclic
edge-connectivity $4$, no $6$-cycle and colouring defect $4$. These
are the snarks of Theorem~\ref{thm:family}(i).

We now determine the factors from which $G_t$ can be built. Chladn\'y
and \v{S}koviera proved that a bicritical snark decomposes at each of
its cycle-separating $4$-edge-cuts into two smaller bicritical
snarks, of which it is a dot product with the edges of the cut as
joining edges \citep[Theorem~7.1]{CS10}. Repeating this on the snarks
that arise gives the \emph{factorisation chains} of the snark; a
factorisation chain whose members are all cyclically
$5$-edge-connected is a \emph{composition chain}, and its members are
\emph{composition factors} \citep[Section~7]{CS10}. By Theorem~C
of~\citep{CS10}, any two composition chains of a bicritical snark are
\emph{equivalent}: they consist of the same snarks, up to isomorphism,
with the same multiplicities. For a hypohamiltonian permutation snark
the members of all factorisation chains are again hypohamiltonian
permutation snarks \citep[Corollary~1.3]{U26}.

\begin{corollary}\label{cor:petersen-factors}
For every $t\geq0$, every composition chain of $G_t$ consists of
$7+3t$ copies of the Petersen graph.
\end{corollary}

\begin{proof}
By Section~\ref{sec:block}, $H$ is an iterated dot product of three
Petersen graphs. Hence $G_0=H\cdot(H\cdot P)$ is an iterated dot
product of seven Petersen graphs, and each step $G_{t+1}=H\cdot G_t$
adds three. Decomposing $G_t$ successively at the joining edges of
these dot products returns their factors, and so gives a
factorisation chain of $G_t$ that consists of $7+3t$ copies of the
Petersen graph. The Petersen graph is cyclically $5$-edge-connected,
so this is a composition chain. The snark $G_t$ is hypohamiltonian and
hence bicritical, and by Theorem~C of~\citep{CS10} every composition
chain of $G_t$ is equivalent to it.
\end{proof}

All composition factors of $G_t$ thus have colouring defect $3$,
while $G_t$ itself has defect $4$.

\section{Two constructions from Petersen graphs}\label{sec:new}

We now construct five of the seven snarks of
Theorem~\ref{thm:examples}, those of orders $90$, $114$, $130$, $194$
and $226$; the other two are defined in Section~\ref{sec:rims}. Four
auxiliary snarks $Q_{34}$, $R_{42}$, $R_{50}$ and $T_{58}$, which we
call the \emph{parents}, are iterated dot products of Petersen
graphs. The snarks $X_{90}$ and $X_{114}$ are dot products of two
parents. Each of $X_{130}$, $X_{194}$ and $X_{226}$ is obtained from
one parent by deleting a path with three vertices and joining four
copies of the resulting $5$-pole, which gives cyclic
edge-connectivity $5$.

\subsection{The parents}

Number the vertices of the Petersen graph $P$ by $0,\ldots,9$ so that
$0,1,2,3,4$ are the consecutive vertices of a $5$-cycle, the vertex
$i$ is adjacent to $i+5$ for $0\le i<5$, and the remaining edges form
the $5$-cycle $5,7,9,6,8$. Let $S$ be the copy of $P$ in which each
vertex $i$ is renamed $\sigma(i)$, where
\[
 (\sigma(0),\sigma(1),\ldots,\sigma(9))=(0,4,2,7,6,8,5,9,3,1).
\]
Let $F$ be a cubic graph with vertices $0,\ldots,k-1$, and let $ab$
and $cd$ be independent edges of $F$. The \emph{insertion}
$\iota_1(a,b,c,d)$ is the dot product $F\cdot P$ in which $ab$ and $cd$ are
removed from $F$, the vertices $0$ and $5$ are deleted from a new
copy of $P$, and $a,b,c,d$ are joined to the vertices $1,4,7,8$ of
the copy, in this order. The insertion $\iota_2(a,b,c,d)$ deletes the
vertices $0$ and $1$ of the copy and joins $a,b,c,d$ to its vertices
$4,5,2,6$. In both cases the eight remaining vertices of the copy,
taken in increasing order, receive the numbers $k,\ldots,k+7$. Each
column of the following table lists insertions that are applied from
top to bottom, starting from the graph named at its head.

\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}lll@{}}
\toprule
$Q_{34}$ from $P$ & $R_{50}$ from $S$ & $T_{58}$ from $P$ \\
\midrule
$\iota_1(2,7,1,6)$    & $\iota_2(1,6,2,9)$      & $\iota_1(0,4,9,6)$ \\
$\iota_1(5,8,14,17)$  & $\iota_2(15,17,3,7)$    & $\iota_1(0,1,17,14)$ \\
$\iota_1(11,12,22,25)$& $\iota_1(2,10,19,24)$   & $\iota_1(3,4,22,24)$ \\
                 & $\iota_1(8,9,27,28)$    & $\iota_1(28,27,6,8)$ \\
                 & $\iota_1(1,12,35,36)$   & $\iota_1(19,18,38,41)$ \\
                 &                   & $\iota_1(43,44,15,9)$ \\
\bottomrule
\end{tabular}
\end{center}
The subscripts are the orders of the resulting graphs. The graph
$R_{42}$ is obtained from $S$ by the first four insertions of the
middle column. By Section~\ref{sec:block} an insertion turns a snark
into a snark, so all four parents are snarks.

\subsection{The two dot products}

The snarks $X_{90}$ and $X_{114}$ are the dot products
$R_{42}\cdot R_{50}$ and $T_{58}\cdot T_{58}$ specified in the next
table. The edges $ab$ and $cd$ are removed from the left factor, the
adjacent vertices $x$ and $y$ are deleted from the right factor, and
$a,b,c,d$ are joined, in this order, to the four vertices in the last
column. The first two of these are the neighbours of $x$ and the last
two are those of $y$, in the numbering of the right factor.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}clccc@{}}
\toprule
 & Product & $(a,b,c,d)$ & $(x,y)$ & Neighbours of $x,y$ \\
\midrule
$X_{90}$ & $R_{42}\cdot R_{50}$ & $(1,12,35,36)$ & $(44,45)$ & $(43,48,49,12)$\\
$X_{114}$ & $T_{58}\cdot T_{58}$ & $(26,27,54,57)$ & $(50,54)$ & $(43,51,56,57)$\\
\bottomrule
\end{tabular}
\end{center}
By Section~\ref{sec:block}, $X_{90}$ and $X_{114}$ are snarks with
cyclic edge-connectivity $4$.

\subsection{Four negators}

Let $F$ be a snark and let $x,y,z$ be the consecutive vertices of a
path in $F$. The deletion of $x$, $y$ and $z$ leaves a $5$-pole with
two dangling edges at the remaining neighbours of $x$, two at the
remaining neighbours of $z$, and one at the third neighbour $s$ of
$y$. Such a $5$-pole is called a \emph{negator}
\citep[Section~3]{MS19}. It owes its name to the following property
\citep[Section~5.1]{MRS22}: in every proper $3$-edge-colouring of a
negator, exactly one of the two pairs of dangling edges, the pair at
the neighbours of $x$ and the pair at the neighbours of $z$, is
monochromatic. We denote the neighbours of one of $x$ and $z$ by
$a,\hat a$ and those of the other by $b,\hat b$.

Take four negators $D_0,D_1,D_2,D_3$, each cut from a snark, with
indices modulo $4$, and write $a_i,\hat a_i,b_i,\hat b_i,s_i$ for the
vertices of $D_i$ just named. For each $i$ add a new vertex $w_i$,
the edges $a_iw_i$ and $w_ib_{i+1}$, and the edge
$\hat a_i\hat b_{i+1}$. Add
the edges $s_0s_2$ and $s_1s_3$. Finally add two adjacent vertices
$p$ and $q$, and join $p$ to $w_0$ and $w_2$ and $q$ to $w_1$ and
$w_3$, as in Figure~\hyperlink{gp:fig:negators}{5}. This is the construction of Class~34-D of Maz\'ak, Rajn\'ik
and \v{S}koviera \citep[Figure~23]{MRS22}, who prove that the
resulting cubic graph has no proper $3$-edge-colouring
\citep[pp.~31--32]{MRS22}. When the four negators are cut from a
snark of order $n$, the graph has $6+4(n-3)$ vertices.

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:negators}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,
  pole/.style={draw=matchone,fill=matchone!6,rounded corners=3pt,
               minimum height=10mm,minimum width=13mm},
  vertex/.style={circle,fill=black,inner sep=1.9pt},
  bridge/.style={preaction={draw=white,line width=3.6pt}}]
\foreach \i/\x/\y in {0/-3.55/1.95,1/3.55/1.95,2/3.55/-1.95,3/-3.55/-1.95}
  \node[pole] (d\i) at (\x,\y) {$D_{\i}$};
\draw[matchtwo] (d0) -- (d2);
\draw[matchtwo,bridge] (d1) -- (d3);
\draw (d0) to[bend left=22] (d1) (d1) to[bend left=30] (d2)
      (d2) to[bend left=22] (d3) (d3) to[bend left=30] (d0);
\foreach \i/\x/\y/\pos in {0/0/1.95/above,1/3.55/0/below left,2/0/-1.95/below,3/-3.55/0/above right}{
  \pgfmathtruncatemacro{\j}{mod(\i+1,4)}
  \node[vertex,label={\pos:$w_{\i}$}] (w\i) at (\x,\y) {};
  \draw (d\i) -- (w\i) -- (d\j);
}
\node[vertex] (p) at (-1.3,0.14) {};
\node[vertex] (q) at (0.8,0.99) {};
\draw[bridge] (w0) -- (p) -- (w2);
\draw[bridge] (w3) .. controls (-1.1,-1.45) and (0.8,-1.3) .. (q) -- (w1);
\draw[bridge] (p) -- (q);
\node[left,inner sep=3pt] at (p) {$p$};
\node[above,inner sep=3pt] at (q) {$q$};
\end{tikzpicture}
\caption{The construction from four negators, drawn as boxes. The two diagonals are the edges $s_0s_2$ and $s_1s_3$. The path through $w_i$ joins $a_i$ to $b_{i+1}$, and the outer arc from $D_i$ to $D_{i+1}$ is the edge $\hat a_i\hat b_{i+1}$.}
\end{figure}
\endgroup
\ifnum\value{figure}=5\relax\else
  \PackageError{graph-puzzles}{Check references to fig:negators}{}\fi

The snarks $X_{130}$, $X_{194}$ and $X_{226}$ arise in this way from
four copies of a negator cut from one parent. The next table gives
the parent, the deleted path, and the vertices
$a,\hat a,b,\hat b,s$ in the
copies $D_i$ with $i$ even and with $i$ odd, all in the numbering of
the parent.
\begin{center}
\fontsize{10}{13}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccccc@{}}
\toprule
 & Parent & $(x,y,z)$ & $(a,\hat a,b,\hat b,s)$, $i$ even & $(a,\hat a,b,\hat b,s)$, $i$ odd \\
\midrule
$X_{130}$ & $Q_{34}$ & $(12,29,28)$ & $(13,16,32,27,33)$ & $(16,13,27,32,33)$\\
$X_{194}$ & $R_{50}$ & $(44,45,12)$ & $(43,48,17,11,49)$ & $(48,43,11,17,49)$\\
$X_{226}$ & $T_{58}$ & $(43,50,54)$ & $(56,57,47,42,51)$ & $(56,57,47,42,51)$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Cores inside one building block}\label{sec:project}

As in Section~\ref{sec:defect}, we describe a $3$-array by labelling
every edge with the set of indices of the members that contain it,
and we identify the indices $1,2,3$ with the three non-zero elements
of $\mathbb Z_2\times\mathbb Z_2$, so that a singleton label is a
non-zero element of this group. Let $W$ be a set of vertices such
that every edge with exactly one end in $W$ is simply covered. Each
member of the array is a perfect matching, so the number of its edges
that leave $W$ has the parity of $|W|$. The three non-zero elements
add up to zero. Hence the labels of the edges that leave $W$ add up
to zero.

\begin{lemma}\label{lem:project}
Let $X$ be a cubic graph with a $3$-array $\mathcal A$.
\begin{enumerate}
\item Suppose that $X$ arises from four negators by the construction
above, each negator being cut from a snark, and that all edges of the
core of $\mathcal A$ join two vertices of one negator, cut from the
snark $F$. Then $F$ has a $3$-array with the same core and the same labels on the
edges of the core.
\item Suppose that $X$ is a dot product of two snarks and that all
edges of the core of $\mathcal A$ join two vertices of one of the two
shores. Then the factor from which this shore is cut has a $3$-array with the same
core and the same labels on the edges of the core.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $D_j$ be the negator that contains the core. Every edge of
$X$ outside $D_j$ is simply covered, and so are the dangling edges of
$D_j$. For each $i$ let $a_i^*$ be the sum of the labels of the two
dangling edges of $D_i$ at $a_i$ and $\hat a_i$, let $b_i^*$ be the
corresponding sum for $b_i$ and $\hat b_i$, and let $s_i^*$ be the
label of the dangling edge at $s_i$. The five dangling edges of $D_i$
are the edges that leave $V(D_i)$, so
\[
              a_i^*+b_i^*=s_i^*\ne0
\]
for every $i$, including $i=j$. For $i\neq j$ the labels form a proper
$3$-edge-colouring of $D_i$, and a pair of dangling edges is
monochromatic exactly when its labels add up to zero. By the negator
property exactly one of $a_i^*$ and $b_i^*$ is zero.

Suppose that one of $a_j^*$ and $b_j^*$ is zero as well. Let $c_i$ be the
label of the edge that joins $w_i$ to $p$ or to $q$. The label of
$\hat a_i\hat b_{i+1}$ occurs in both $a_i^*$ and $b_{i+1}^*$, and the three
labels at $w_i$ are distinct and add up to zero. Hence
\[
              a_i^*+b_{i+1}^*=c_i\ne0.
\]
If $a_i^*=0$, then $b_{i+1}^*\neq0$ and therefore $a_{i+1}^*=0$. Thus
either $a_i^*=0$ for all $i$ or $b_i^*=0$ for all $i$. In the first case
$c_i=b_{i+1}^*=s_{i+1}^*$ for all $i$, and in the second
$c_i=a_i^*=s_i^*$. The edge $s_is_{i+2}$ gives
$s_i^*=s_{i+2}^*$, so in both cases $c_0=c_2$. This is
impossible, because $c_0$ and $c_2$ are the labels of two simply
covered edges at $p$.

Therefore $a_j^*$ and $b_j^*$ are non-zero. Since their sum $s_j^*$ is
non-zero, the elements $a_j^*$, $b_j^*$ and $s_j^*$ are distinct. In
$F$, let $x,y,z$ be the deleted path, named so that $x$ is adjacent
to $a_j$ and $\hat a_j$. Give the edges $a_jx$, $\hat a_jx$, $b_jz$, $\hat b_jz$
and $s_jy$ of $F$ the labels of the corresponding dangling edges of
$D_j$, so that $s_jy$ has the label $s_j^*$, and give $xy$ and $zy$
the singleton labels $a_j^*$ and $b_j^*$. The two labels at $x$ other
than that of $xy$ are distinct and add up to $a_j^*$, so the three
labels at $x$ are distinct. The same holds at $z$, and at $y$ the
labels are $a_j^*,b_j^*,s_j^*$. Together with the labels of
$\mathcal A$ on the edges of $D_j$ this defines a $3$-array of $F$.
All edges of $F$ outside $D_j$ are simply covered, so the core and
its labels are unchanged.

(ii) Let $X=A\cdot B$ in the notation of Section~\ref{sec:block}.
The shore that does not contain the core is properly coloured by the
labels, together with its four dangling edges. Suppose first that
this is the right shore. By Section~\ref{sec:block} its boundary
pairs are monochromatic, so $aa'$ and $bb'$ have a common label $i$,
and $cc'$ and $dd'$ have a common label $i'$. Labelling $ab$ with $i$
and $cd$ with $i'$ extends the labels of the left shore to a
$3$-array of $A$. Suppose next that the properly coloured shore is
the left one. Then both boundary pairs carry the same two distinct
labels $i$ and $i'$. We restore $x$ and $y$, give the edges from $x$
to $a',b'$ and from $y$ to $c',d'$ the labels of the corresponding
joining edges, and give $xy$ the third singleton label. This extends
the labels of the right shore to a $3$-array of $B$. In both cases
the restored edges are simply covered, so the core and its labels are
unchanged.
\end{proof}

\section{Defect and hypohamiltonicity}\label{sec:verification}

In this section we complete the proof of Theorem~\ref{thm:examples}.
The enumerations of this section (short cycles, the numbers $I$ defined
below, the origins of the octagons, and Hamiltonian cycles of
vertex-deleted subgraphs) were carried out by computer on the seven
explicit graphs.

The five snarks of Section~\ref{sec:new} have the following
numbering. We number the vertices of $X_n$ by $0,\ldots,n-1$. In
$X_{90}$ and $X_{114}$ the vertices of the left shore precede those
of the right shore. In $X_{130}$, $X_{194}$ and $X_{226}$ the order
is $p,q,w_0,w_1,w_2,w_3$, followed by the vertices of $D_0$, $D_1$,
$D_2$ and $D_3$. Within each shore and each $D_i$ the vertices are
taken in the increasing order of their numbers in the parent. The
snarks $X_{82}$ and $X_{154}$ are defined in
Section~\ref{sec:rims} by their rims and spokes.

\subsection{The two rims}\label{sec:rims}

For the five snarks of Section~\ref{sec:new} we specify a set $U$ of
$n/2$ vertices of $X_n$ by means of the following sets of vertices of the parents; the subscript $Q$, $R$ or
$T$ refers to $Q_{34}$, $R_{50}$ or $T_{58}$.
\begin{center}
\fontsize{10}{13}\selectfont
\begin{tabular}{@{}cl@{}}
\toprule
 & Vertices of the parent \\
\midrule
$U_Q$ & $0,1,5,6,8,11,15,16,18,19,20,21,26,30,33$\\
$U_Q'$ & $0,1,4,6,9,14,15,16,17,22,23,24,25,27,31,32$\\
$U_R$ & $0,2,4,8,9,10,14,15,17,20,21,23,25,26,29,30,33,34,35,36,37,43,47,48$\\
$U_R'$ & $0,1,4,5,6,12,13,15,17,19,20,21,24,27,28,31,32,38,39,40,41,42,46,49$\\
$U_T$ & $\{0,1,2,3,4\}\cup\{10+8i+j:0\le i<6,\ 0\le j<4\}$ \\
\bottomrule
\end{tabular}
\end{center}
A set of the table is applied to a shore or to a negator by taking
those of its vertices that remain there. In $X_{90}$ the set $U$
consists of the vertices of $U_R'$ in the left shore and the vertices
of $U_R$ in the right shore, and in $X_{114}$ of the vertices of $U_T$
in both shores. In the remaining three snarks $U$ contains $p$, $w_0$
and $w_2$, and its vertices in $D_i$ are given by the first set of
the following pairs when $i$ is even and by the second when $i$ is
odd.
\[
 X_{130}:\ (U_Q,U_Q'),\qquad X_{194}:\ (U_R,U_R'),\qquad
 X_{226}:\ (V(T_{58})\setminus U_T,\,U_T).
\]
In each of the five graphs every vertex has exactly two neighbours on
its own side of the partition $\{U,V(X_n)\setminus U\}$, and each
side induces a connected subgraph. Both sides therefore induce cycles
of length $m=n/2$, which are the rims of a permutation $2$-factor of
$X_n$. The graphs $X_{130}$, $X_{194}$ and $X_{226}$ are uncolourable by the
result of Maz\'ak, Rajn\'ik and \v{S}koviera quoted in
Section~\ref{sec:new}. Hence they are permutation snarks
\citep[Section~1]{MS19}, and so are the snarks $X_{90}$ and $X_{114}$.

We order each rim cyclically, starting at its least vertex and
moving first to the smaller of the two neighbours of that vertex on
the rim. Let $u_0,\ldots,u_{m-1}$ be the vertices of the rim induced
by $U$ in this order, and $v_0,\ldots,v_{m-1}$ those of the other
rim. The spokes are $u_iv_{\pi(i)}$ for a permutation $\pi$ of
$\mathbb Z_m$.

For $n\in\{82,154\}$ and $m=n/2$, the graph $X_n$ has the vertices
$u_i$ and $v_i$ with $i\in\mathbb Z_m$ and the edges
\[
 u_iu_{i+1},\qquad v_iv_{i+1},\qquad u_iv_{\pi(i)},
\]
where the permutation $\pi$ of $\mathbb Z_m$ is given by the
following table.
\begin{center}
\fontsize{9.5}{12.5}\selectfont
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rl@{}}
\toprule
$n$ & $\pi(0),\pi(1),\ldots,\pi(m-1)$\\
\midrule
$82$ & $0,\,34,\,36,\,21,\,2,\,4,\,33,\,38,\,40,\,26,\,28,\,6,\,11,\,13,\,19,\,17,\,10,\,16,\,9,\,15,\,20,$\\
 & $18,\,8,\,12,\,14,\,5,\,7,\,25,\,27,\,37,\,22,\,32,\,1,\,31,\,39,\,3,\,35,\,24,\,30,\,23,\,29$\\
\addlinespace
$154$ & $22,\,47,\,45,\,53,\,55,\,49,\,76,\,52,\,58,\,51,\,57,\,50,\,48,\,59,\,54,\,56,\,46,\,11,\,21,\,8,$\\
 & $17,\,25,\,10,\,24,\,5,\,19,\,12,\,18,\,23,\,7,\,9,\,14,\,16,\,27,\,4,\,26,\,3,\,13,\,15,\,6,$\\
 & $20,\,29,\,2,\,28,\,74,\,60,\,75,\,64,\,71,\,65,\,67,\,69,\,73,\,62,\,72,\,61,\,66,\,68,\,63,\,43,$\\
 & $33,\,35,\,30,\,41,\,39,\,32,\,38,\,31,\,37,\,1,\,40,\,34,\,36,\,44,\,42,\,70,\,0$\\
\bottomrule
\end{tabular}
\end{center}
Every edge outside the cycles $u_0u_1\cdots u_{m-1}$ and
$v_0v_1\cdots v_{m-1}$ joins one of them to the other, so both cycles
are induced, and they are the rims of a permutation $2$-factor.
Neither $X_{82}$ nor $X_{154}$ has a proper $3$-edge-colouring; this
was verified by the count of Section~\ref{sec:opposite}, which for an
empty core counts the proper $3$-edge-colourings. Hence both graphs
are permutation snarks. Throughout this section $u_i$, $v_i$ and
$\pi$ have the meaning just explained, which depends on $n$.

\subsection{Short cycles and cuts}

Let $c_k$ be the number of $k$-cycles of $X_n$. Exhaustive enumeration
of the cycles of length at most $8$ gives $c_3=c_4=c_6=0$ for all seven
snarks, so they have girth $5$ and are hexagon-free. The other counts
are as follows; the last two columns are explained below the table.
\begin{center}
\small
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$n$ & $c_5$ & $c_7$ & $c_8$ & $I$ & Origins of the octagons \\
\midrule
$82$  & $16$ & $7$  & $23$ & $4$ & \\
$90$  & $21$ & $7$  & $10$ & $4$ & $0,1,2,3,4$ on each shore\\
$114$ & $22$ & $3$  &  $8$ & $4$ & $1,4,5,6$ and $1,3,4,5$\\
$130$ & $28$ & $16$ & $52$ & $0$ & \\
$154$ & $29$ & $14$ & $49$ & $0$ & \\
$194$ & $40$ & $16$ & $16$ & $0$ & $0,2,3,4$ in each copy\\
$226$ & $40$ & $8$  & $12$ & $0$ & $1,3,4$ in each copy\\
\bottomrule
\end{tabular}
\end{center}

The column $I$ gives the number of pairs $(i,k)$ with
$3\le k\le m-3$ for which $\pi$ maps the cyclic interval
$\{i,i+1,\ldots,i+k-1\}$ of $\mathbb Z_m$ onto a cyclic interval.
It decides the cyclic edge-connectivity. Suppose that $X_n$ has a
cycle-separating edge-cut with at most four edges. After its deletion
some component contains a cycle; let $W$ be its vertex set. Then at
most four edges leave $W$, and both $W$ and its complement induce
subgraphs that contain cycles. If one rim lay entirely in $W$ or
entirely in its complement, then the other of these two sets would be
contained in the other rim. A proper part of a rim induces a forest,
and a whole rim is joined to the rest of the graph by $m$ spokes, so
this is impossible. Hence both rims meet both sets, each rim contains
exactly two of the edges that leave $W$, and none of these edges is a
spoke. Then $W$ meets the first rim in a cyclic interval of some
length $k$ and the second rim in the image of this interval under $\pi$,
which is again a cyclic interval. Both sides contain a cycle and the
girth is $5$, so $2k\ge5$ and $2(m-k)\ge5$, that is,
$3\le k\le m-3$. Consequently $I=0$ implies
$\lambda_c(X_n)\ge5$. In a snark of girth $5$ the five edges that
leave a pentagon form a cycle-separating cut. The five neighbours
outside the pentagon are distinct by the girth condition, so the
remaining $r\ge5$ vertices induce $(3r-5)/2\ge r$ edges and hence
contain a cycle. Thus $\lambda_c(X_n)=5$ for
$n\in\{130,154,194,226\}$. For $n=82$ the permutation $\pi$ maps the
interval $\{12,13,\ldots,24\}$ onto the interval
$\{8,9,\ldots,20\}$. Exactly four edges, all of them on the rims,
leave the set of the $26$ vertices $u_i$ with $12\le i\le24$ and $v_j$
with $8\le j\le20$. A set of $r\ge6$ vertices with exactly four edges
leaving it induces $(3r-4)/2\ge r$ edges and hence contains a cycle,
so these four edges form a cycle-separating cut and
$\lambda_c(X_{82})=4$.

The last column of the table concerns the octagons of the four snarks
of defect $5$, those with $n\in\{90,114,194,226\}$. Each parent arises from a Petersen graph by
insertions. We say that a vertex of a parent has \emph{origin} $0$ if
it belongs to the initial Petersen graph, and origin $j$ if it
belongs to the copy of $P$ added by the $j$-th insertion. In each of
the four snarks, every octagon lies in one shore or in one negator
$D_i$, and its eight vertices have the same origin. The table lists
these origins, one for each octagon of a shore or of a copy.

\subsection{The exact defects}

All seven rim lengths $m$ are odd. For $i\in\mathbb Z_m$ let $M^{(i)}$ be
the perfect matching of $X_n$ that consists of the spoke
$u_iv_{\pi(i)}$ and of the perfect matchings of the two paths
obtained from the rims by deleting $u_i$ and $v_{\pi(i)}$. Consider
the $3$-array formed by the set of all spokes, $M^{(i)}$ and $M^{(j)}$,
where $i\ne j$. Every spoke is covered. On the first rim, $u_i$ and
$u_j$ are joined by one arc of odd length $\ell$ and one of even length.
Starting from $u_i$, the first, third and every further
odd-numbered edge of the odd arc, $(\ell+1)/2$ edges in all, belong to
neither $M^{(i)}$ nor $M^{(j)}$, the other edges of this arc belong to
both, and every edge of the even arc belongs to exactly one of them.
The same holds on the second rim, where $v_{\pi(i)}$ and
$v_{\pi(j)}$ are joined by an arc of odd length $\ell'$. The array
therefore has $(\ell+\ell'+2)/2$ uncovered edges. The following choices give
the upper bounds $\df(X_n)\le4$ for $n\in\{82,130,154\}$ and
$\df(X_n)\le5$ for the other four orders.
\begin{center}
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
$n$ & $(i,j)$ & $(\pi(i),\pi(j))$ & $(\ell,\ell')$ & Uncovered edges \\
\midrule
$82$  & $(1,6)$ & $(34,33)$ & $(5,1)$ & $4$\\
$90$  & $(0,1)$ & $(7,0)$   & $(1,7)$ & $5$\\
$114$ & $(3,6)$ & $(46,41)$ & $(3,5)$ & $5$\\
$130$ & $(2,7)$ & $(30,29)$ & $(5,1)$ & $4$\\
$154$ & $(4,7)$ & $(55,52)$ & $(3,3)$ & $4$\\
$194$ & $(3,6)$ & $(49,54)$ & $(3,5)$ & $5$\\
$226$ & $(2,5)$ & $(58,63)$ & $(3,5)$ & $5$\\
\bottomrule
\end{tabular}
\end{center}

All seven snarks are hexagon-free, so their defects are at least $4$
by \citep[Theorem~3.3]{KMNS24}, and
$\df(X_{82})=\df(X_{130})=\df(X_{154})=4$. Let
$n\in\{90,114,194,226\}$ and suppose that $X_n$ had a $3$-array with
four uncovered edges. It would be optimal. In a simple triangle-free bridgeless
cubic graph of defect at most $5$, the core of every optimal array is
a union of disjoint cycles \citep[Theorem~2.11]{S15}. Uncovered and
doubly covered edges alternate on each of these cycles, as in
Section~\ref{sec:completion}. The cycles are therefore even, have
length at least $6$, and have eight edges in all, so the core is an
octagon. This octagon lies in one shore or in one negator, and by
Lemma~\ref{lem:project} it is the core of a $3$-array of the
corresponding parent. Let $j$ be the origin of its vertices. The
parent arises from its initial Petersen graph by, say, $r$
insertions, each of which is a dot product of snarks with right
factor $P$. For the last of them the octagon lies in the left shore
if $j<r$ and in the right shore if $j=r$. We apply
Lemma~\ref{lem:project} to the insertions $r,r-1,\ldots,j+1$ in turn,
each time passing to the left factor, and for $j\ge1$ once more to
the $j$-th insertion, passing to its right factor. The result is a
$3$-array of the Petersen graph with an octagonal core, hence with
exactly four uncovered edges.

No such array exists. The Petersen graph has exactly six perfect
matchings, every edge lies in exactly two of them, and any two of
them share exactly one edge. An array with three distinct members
therefore covers $12$ of the $15$ edges and leaves three uncovered,
an array with two distinct members leaves six uncovered, and an array
with a single member leaves ten. This contradiction shows that
$\df(X_n)=5$ for $n\in\{90,114,194,226\}$.

\subsection{Hamiltonian cycles after a deletion}\label{sec:deletions}

For a vertex $v$ of $X_n$ let $h(v)$ be the number of Hamiltonian
cycles of $X_n-v$. The least and the greatest value of $h$ are as
follows.
\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
$n$ & $\min_v h(v)$ & $\max_v h(v)$ \\
\midrule
$82$ & $472$ & $4\,728$\\
$90$ & $396$ & $8\,678$\\
$114$ & $5\,404$ & $202\,242$\\
$130$ & $87\,600$ & $680\,264$\\
$154$ & $669\,424$ & $13\,900\,432$\\
$194$ & $17\,574\,066$ & $593\,840\,278$\\
$226$ & $1\,041\,530\,930$ & $39\,237\,118\,232$\\
\bottomrule
\end{tabular}
\end{center}

The numbers $h(v)$ were computed by dynamic programming. The vertex set
of $X_n$ is assembled from single vertices by successive unions of two
disjoint sets. For each set $W$ that arises, and for each pairing of
some of the edges leaving $W$, we record the number of systems of
disjoint paths that cover $W-v$ and join these edges as prescribed by
the pairing. At a single vertex we select two incident edges, or
none at the omitted vertex. At a union, the two parts must select
the same edges between them. We join their paths along these edges,
multiply the counts and sum over choices giving the same pairing.
We discard closed cycles except at the last union, where we require
exactly one. Each part of the last union has at least two vertices,
so a cycle through all but one vertex must meet both parts.

By the table, $h(v)>0$ for every vertex $v$ of each of the seven
snarks. A snark has no Hamiltonian cycle, as noted at the end of the
proof of Lemma~\ref{lem:hypojoin}. Hence the seven snarks are
hypohamiltonian, and the proof of Theorem~\ref{thm:examples} is
complete.

The snarks $G$, $X_{90}$, $X_{130}$ and $X_{194}$ are available in
the House of Graphs database under the identifiers
\href{https://houseofgraphs.org/graphs/58070}{58070},
\href{https://houseofgraphs.org/graphs/58245}{58245},
\href{https://houseofgraphs.org/graphs/58248}{58248} and
\href{https://houseofgraphs.org/graphs/58249}{58249}.

\section{Optimal arrays and Fulkerson covers}\label{sec:opposite}

We test the second assertion of the double-core conjecture on the
snarks $G$ and $X_n$ by means of the criterion of
Section~\ref{sec:completion}. At the end of the section we describe a
bicritical snark for which the first assertion fails.

\begin{proposition}\label{prop:completion}
Every optimal array of $G$ and of $X_{130}$ extends to a Fulkerson
cover. Each of the four snarks $X_{90},X_{114},X_{194},X_{226}$ of
defect $5$ contains a decagon, and each of $X_{82}$ and $X_{154}$ an
octagon, that is a one-sided core and the core of an optimal array.
In particular, each of these six snarks has an optimal array that
extends to no Fulkerson cover.
\end{proposition}

\begin{proof}
The optimal arrays of $G$ are enumerated in
Appendix~\ref{app:arrays}, where it is shown that each of them
extends to a Fulkerson cover.

For the other snarks we count arrays with a prescribed core. Let $C$
be a cycle of even length in a cubic graph and let $E_0$ be one of the
two perfect matchings of $C$. We count the ordered triples
$(M_1,M_2,M_3)$ of perfect matchings that leave exactly the edges of
$E_0$ uncovered, doubly cover the other edges of $C$, and simply cover
every edge outside $C$. These triples are counted by dynamic programming
over the same sets as in Section~\ref{sec:deletions}; it records, for each
set $W$ and each assignment of labels to the edges leaving $W$, the
number of admissible labellings of the edges with an end in $W$.
At a vertex we take all partitions of the three indices with the
prescribed label sizes. At a union we multiply counts for assignments
that agree on the shared edges and sum over the labels forgotten.

By \citep[Theorem~2.11]{S15} and the argument of
Section~\ref{sec:verification}, the core of every optimal array of
$X_{130}$ is an octagon. The dynamic programme, applied to both phases of
each of the $52$ octagons of $X_{130}$, shows that $36$ of them are
cores of arrays of both phases and that the other $16$ are cores of no
array. Every
optimal array of $X_{130}$ therefore extends to a Fulkerson cover.
Dividing the total count by six gives $74\,418\,432$ optimal arrays
of $X_{130}$. Indeed, a repeated matching would give at least $65$
doubly covered edges, whereas the core has only four.
One of the $36$
octagons is the octagon
\[
 C_Q=(0,1,15,11,10,2,3,4)
\]
of the negator $D_0$, given in the numbering of $Q_{34}$; it is used
in Section~\ref{sec:families}.

The snarks $X_{82}$ and $X_{154}$ have defect $4$, so an array of one
of them is optimal precisely when its core is an octagon. Of the $23$
octagons of $X_{82}$, $15$ are cores of arrays of both phases and $7$
are cores of no array. The remaining one is
\[
 C_{82}=u_3u_2v_{36}v_{37}u_{29}u_{30}v_{22}v_{21},
\]
which consists of four rim edges and four spokes. It is the core of
$8\,064$ ordered triples that leave its four spokes uncovered and of
no triple that leaves its four rim edges uncovered. Of the $49$
octagons of $X_{154}$, $34$ are cores of arrays of both phases and
$14$ are cores of no array. The remaining one is
\[
 C_{154}=u_{40}v_{20}v_{19}u_{25}u_{24}v_5v_6u_{39},
\]
again with four rim edges and four spokes. It is the core of
$77\,654\,016$ ordered triples that leave its four spokes uncovered
and of no triple that leaves its four rim edges uncovered. Thus
$C_{82}$ and $C_{154}$ are one-sided cores.

For the snarks of defect $5$ we use two decagons $C_R$ and $C_T$,
given in the numbering of the parents $R_{50}$ and $T_{58}$. The
decagon $C_R$ lies in the right shore of $X_{90}$ and in the negator
$D_0$ of $X_{194}$, and $C_T$ lies in the right shore of $X_{114}$
and in the negator $D_0$ of $X_{226}$. In cyclic order,
\[
\begin{aligned}
 C_R&=(43,47,49,46,48,36,37,9,1,42),\\
 C_T&=(5,7,2,1,6,16,12,11,10,0).
\end{aligned}
\]
The computation gives the following numbers of ordered triples whose
core is the decagon and which doubly cover its first edge, the edge
$\{43,47\}$ of $C_R$ or $\{5,7\}$ of $C_T$.
\begin{center}
\small
\begin{tabular}{@{}crr@{}}
\toprule
Core & Graph & Ordered triples\\
\midrule
$C_R$ & $X_{90}$ & $51\,408$\\
      & $X_{194}$ & $24\,627\,929\,472$\\
$C_T$ & $X_{114}$ & $204\,672$\\
      & $X_{226}$ & $184\,118\,188\,032$\\
\bottomrule
\end{tabular}
\end{center}
All four numbers are positive. An array with a decagonal core has
five uncovered edges, so each of the four snarks has an optimal array
whose core is one of the two decagons and in which the first edge is
doubly covered. We show that no array has the same core and the
opposite phase, so that the decagon is a one-sided core. The argument
rests on one observation: if $xy$ is a
doubly covered edge of a core that is a cycle, then the simply covered
edges at $x$ and at $y$ have the same label, namely the index missing
from the label of $xy$.

Suppose that an array of $X_{90}$ or of $X_{194}$ has core $C_R$ and
leaves its first edge uncovered. By Lemma~\ref{lem:project}, $R_{50}$
has an array with the same core and the same labels on it. In this
array the edges $\{42,43\}$ and $\{46,48\}$ of $C_R$ are doubly
covered. The first of them shows that $\{43,44\}$ and $\{42,46\}$
have the same label, and the second that $\{42,46\}$ and $\{48,44\}$
do. Thus two simply covered edges at the vertex $44$ have the same
label, a contradiction.

Suppose that an array of $X_{114}$ or of $X_{226}$ has core $C_T$ and
leaves its first edge uncovered. By Lemma~\ref{lem:project} the same
holds for an array of $T_{58}$. All vertices of $C_T$ have origin $0$
or $1$, so $C_T$ lies in the left shore of each of the insertions
$6,5,\ldots,2$, and a repeated application of
Lemma~\ref{lem:project} gives an array with core $C_T$ and the same
labels in the graph of order $18$ obtained from $P$ by the insertion
$\iota_1(0,4,9,6)$. In this graph the doubly covered edges $\{0,5\}$ and
$\{1,6\}$ of $C_T$ show that $\{5,8\}$, $\{0,1\}$ and $\{6,8\}$ have
the same label, a contradiction at the vertex $8$.
\end{proof}

Since every hypohamiltonian snark is critical, the six snarks refute
the second assertion of the double-core conjecture, and three of
them, $X_{154}$, $X_{194}$ and $X_{226}$, are cyclically
$5$-edge-connected. Section~\ref{sec:families} extends $X_{82}$,
$X_{90}$, $X_{154}$ and $X_{194}$ to infinite families with the same
property. The first assertion of the conjecture holds vacuously for
all these snarks, which are hexagon-free. For permutation snarks that
contain a hexagon we have the following statement, which was used in
the Introduction.

\begin{proposition}\label{prop:permhex}
A permutation snark has colouring defect $3$ if and only if it
contains a hexagon. Every hexagon of a permutation snark is the core
of an optimal $3$-array.
\end{proposition}

\begin{proof}
A snark of defect $3$ contains a hexagon
\citep[Theorem~3.3]{KMNS24}. Conversely, let $C$ be a hexagon of a
permutation snark $F$. The rims of $F$ have odd length: if they were
even, colouring the spokes with one colour and the edges of each rim
alternately with the other two would give a proper
$3$-edge-colouring. Hence $C$ is distinct from both rims. A cycle
other than a rim contains an even, positive number of spokes, and two
consecutive spokes on it are separated by at least one rim edge, so a
cycle with four or more spokes has length at least $8$. Thus $C$
contains exactly two spokes, and the graph $F-V(C)$ consists of two
paths that remain of the rims and of spokes that join them. Colouring these
spokes with one colour and the edges of each path alternately with
the other two gives a proper $3$-edge-colouring of $F-V(C)$. By
Theorem~1.4 of~\citep{U26H}, $\df(F)=3$ and $C$ is the core of an
optimal $3$-array.
\end{proof}

For critical snarks in general the first assertion of the double-core
conjecture fails. Let $J$ be the cubic graph with the vertices
$0,1,\ldots,37$ whose edges are the edges of the pentagon
$(0,1,2,3,4)$, the edges of the cycle $(5,6,\ldots,37)$ of length
$33$, and the following $19$ edges, of which the first five join the
pentagon to the long cycle.
\begin{gather*}
\{0,5\},\ \{1,9\},\ \{2,14\},\ \{3,10\},\ \{4,24\},\\
\{6,34\},\ \{7,22\},\ \{8,20\},\ \{11,35\},\ \{12,27\},\ \{13,30\},\ \{15,25\},\\
\{16,32\},\ \{17,28\},\ \{18,36\},\ \{19,23\},\ \{21,29\},\ \{26,31\},\ \{33,37\}.
\end{gather*}

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:order38}
The graph $J$ is a cyclically $5$-edge-connected bicritical snark of
girth $5$ and colouring defect $3$, and it is neither hypohamiltonian
nor a permutation snark. It has exactly seven hexagons. The hexagon
\[
 C_J=(15,16,32,31,26,25)
\]
is the core of exactly $16$ arrays, and each of them leaves the edges
$\{16,32\}$, $\{26,31\}$ and $\{15,25\}$ uncovered. Thus $C_J$ is a
one-sided core. Each of the other six hexagons of $J$ is double-core.
\end{proposition}

\begin{proof}
All assertions were verified by computer. The graph $J$ has six
pentagons, seven hexagons and no shorter cycle. It has $363$ perfect
matchings, and no two of them are disjoint. The complement of two
disjoint perfect matchings of a cubic graph is a third perfect
matching, so $J$ has no proper $3$-edge-colouring. No set of at most
four edges of $J$ is a cycle-separating edge-cut. Hence $J$ is a snark
with $\lambda_c(J)=5$. For each of the $703$ pairs $\{u,v\}$ of
distinct vertices the graph $J-\{u,v\}$ has a proper
$3$-edge-colouring, so $J$ is bicritical. The graph $J-14$ has no
Hamiltonian cycle, and none of the $363$ $2$-factors of $J$ consists
of two induced cycles.

Every snark has defect at least $3$, and exactly $228$ of the
$3$-arrays of $J$ leave three edges uncovered. Hence $\df(J)=3$, these
$228$ arrays are the optimal ones, and the core of each of them is a
hexagon \citep[Theorem~3.3]{KMNS24}. The following
table lists the hexagons of $J$ in cyclic order. For each of them,
$n_0$ is the number of arrays with this core that leave the first,
third and fifth edges of the hexagon uncovered, and $n_1$ the number
of those that leave the other three uncovered.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Hexagon in cyclic order & $n_0$ & $n_1$ \\
\midrule
$(0,1,9,10,3,4)$ & $25$ & $25$\\
$(5,6,34,35,36,37)$ & $24$ & $24$\\
$(7,8,20,19,23,22)$ & $25$ & $25$\\
$(12,13,30,29,28,27)$ & $8$ & $8$\\
$(12,13,30,31,26,27)$ & $16$ & $8$\\
$(26,27,28,29,30,31)$ & $16$ & $8$\\
$(15,16,32,31,26,25)$ & $0$ & $16$\\
\bottomrule
\end{tabular}
\end{center}
The seven pairs of numbers add up to $228$. The last row is the
hexagon $C_J$: no array with core $C_J$ leaves $\{15,16\}$,
$\{31,32\}$ and $\{25,26\}$ uncovered, and $16$ arrays leave the
other three edges uncovered. Each of the other six hexagons is the
core of arrays of both phases and is therefore double-core.
\end{proof}

Proposition~\ref{prop:order38} contains Theorem~\ref{thm:order38}: by
the criterion of Section~\ref{sec:completion}, the $16$ optimal arrays
with core $C_J$ extend to no Fulkerson cover. The snark $J$ thus
violates both assertions of the double-core conjecture, although it
has Fulkerson covers, formed by two complementary arrays on any of
its other six hexagons.

\section{Infinite families}\label{sec:families}

In this section we prove Theorems~\ref{thm:family}
and~\ref{thm:onesided}. Each of the remaining families starts from
one of the snarks $X_{82}$, $X_{90}$, $X_{130}$, $X_{154}$ and
$X_{194}$ and is generated by one step that is repeated. For cyclic
edge-connectivity $4$ the step is a dot product with a fixed left
factor, and for cyclic edge-connectivity $5$ it replaces a negator.

\subsection{Dot products with a fixed left factor}\label{sec:dotfamilies}

Lemma~\ref{lem:project}(ii) passes from a $3$-array of a dot product
to a $3$-array of one of its factors. For the right factor there is a
converse.

\begin{lemma}\label{lem:lift}
Let $A\cdot B$ be a dot product of two snarks, in the notation of
Section~\ref{sec:block}, in which $A$ has a permutation $2$-factor
and the edges $ab$ and $cd$ lie on different rims of $A$. Let
$\mathcal B$ be a $3$-array of $B$ that simply covers the five edges
incident with $x$ or $y$. Then $A\cdot B$ has a $3$-array that agrees
with $\mathcal B$ on the edges of the right shore and simply covers
every other edge.
\end{lemma}

\begin{proof}
We label edges as in Section~\ref{sec:project}. Let $k$ be the label
of $xy$ in $\mathcal B$, and let $i$ and $j$ be the labels of $xa'$
and $xb'$. These three labels are distinct singletons, and the edges
$yc'$ and $yd'$ carry the labels $i$ and $j$ in some order.
Exchanging the names of $c$ and $d$, and with them those of $c'$ and
$d'$, if necessary, we may assume that $yc'$ has label $i$ and $yd'$
has label $j$.

The rims of the snark $A$ have odd length, as in the proof of
Proposition~\ref{prop:permhex}. The rim through $ab$, opened at $ab$,
is therefore a path from $a$ to $b$ with an even number of edges. We
label its edges alternately $j$ and $i$, starting with $j$ at $a$, so
that its edge at $b$ has label $i$. We label the path from $c$ to $d$
that remains of the other rim in the same way, starting with $j$ at
$c$. Finally we give every spoke of $A$ the label $k$ and the joining
edges $aa'$, $bb'$, $cc'$, $dd'$ the labels $i$, $j$, $i$, $j$, and we
keep the labels of $\mathcal B$ on the right shore. Each joining edge
then has the label that $\mathcal B$ gives to the edge of $B$ which it
replaces, and the three labels at every vertex of the left shore are
$i$, $j$ and $k$. Hence every index occurs in exactly one label at
each vertex of $A\cdot B$, and the labelling defines a $3$-array with
the required properties.
\end{proof}

\begin{corollary}\label{cor:rightshore}
Let $A\cdot B$ be a dot product as in Lemma~\ref{lem:lift}, and let
$C$ be a subgraph of $B-\{x,y\}$. Then $C$ is the core of a $3$-array of $A\cdot B$ with
prescribed labels on its edges if and only if it is the core of a
$3$-array of $B$ with the same labels. In particular, a cycle of
$B-\{x,y\}$ is a one-sided core of $A\cdot B$ if and only if it is a
one-sided core of $B$.
\end{corollary}

\begin{proof}
A $3$-array of $B$ with core $C$ simply covers the five edges at $x$
and $y$, which lie outside $C$. The two implications are therefore
Lemma~\ref{lem:project}(ii) and Lemma~\ref{lem:lift}.
\end{proof}

\begin{proposition}\label{prop:fam82}
Put $X_{82}^{(0)}=X_{82}$, and for $t\geq0$ let
$X_{82}^{(t+1)}=H\cdot X_{82}^{(t)}$ be the dot product of
Proposition~\ref{prop:uniformbound}(ii) for a spoke of $X_{82}^{(t)}$ that is
not an edge of $C_{82}$. For every $t\geq0$ the graph $X_{82}^{(t)}$
is a hypohamiltonian permutation snark of order $82+24t$ with girth
$5$, no $6$-cycle, cyclic edge-connectivity $4$ and colouring defect
$4$, and the octagon $C_{82}$ is a one-sided core of $X_{82}^{(t)}$
and the core of an optimal array.
\end{proposition}

\begin{proof}
The first assertion follows from Theorem~\ref{thm:examples} and
Proposition~\ref{prop:uniformbound}(ii) by induction on $t$. By
Section~\ref{sec:block} each rim of a dot product $H\cdot B$ contains
the part of a rim of $B$ that remains in the right shore, so an edge
of the right shore is a spoke of $H\cdot B$ precisely when it is a
spoke of $B$. Each vertex of $C_{82}$ is incident with a spoke of
$X_{82}$ that is an edge of $C_{82}$, so by induction the two
vertices deleted from $X_{82}^{(t)}$ lie outside $C_{82}$, and
$C_{82}$ is a cycle of the right shore of $X_{82}^{(t+1)}$. By
Proposition~\ref{prop:completion} and by
Corollary~\ref{cor:rightshore}, applied $t$ times, $C_{82}$ is a
one-sided core of $X_{82}^{(t)}$. An array whose core is an octagon
leaves four edges uncovered and is therefore optimal.
\end{proof}

For defect $5$ the fixed left factor is the parent $R_{42}$, with the
edges $ab=\{1,12\}$ and $cd=\{35,36\}$ that are removed from it in
$X_{90}=R_{42}\cdot R_{50}$. We write
$R_{42}^{\circ}=R_{42}-\{ab,cd\}$ for the left shore. The following
properties of $R_{42}$ were verified by computer.
\begin{enumerate}
\item[(R1)] The set of the vertices of $U_R'$ that belong to $R_{42}$
and its complement induce cycles of length $21$, which are the rims
of a permutation $2$-factor of $R_{42}$. The edge $ab$ lies on the
first rim and $cd$ on the second, and the edge $\{0,8\}$ is a spoke.
The neighbours of the vertex $0$ are $4$, $6$ and $8$, and those of
the vertex $8$ are $0$, $3$ and $34$.
\item[(R2)] Conditions (i)--(iii) of Lemma~\ref{lem:hypojoin} hold
for $A=R_{42}$ with these edges $ab$ and $cd$. The graph
$R_{42}^{\circ}$ has $63$, $49$, $69$ and $61$ Hamiltonian paths for
the four pairs in (i), taken in the order of the lemma, and $71$
pairs of paths as in (ii); for each vertex $v$ the graph $R_{42}-v$
has between $3$ and $46$ Hamiltonian cycles that contain $ab$ or
$cd$.
\item[(R3)] The graph $R_{42}^{\circ}$ has girth $5$ and is
hexagon-free. In it the distances from $a$ to $c$, from $a$ to $d$,
from $b$ to $c$ and from $b$ to $d$ are $5$, $3$, $7$ and $5$.
\item[(R4)] The vertices $4$ and $34$ have no common neighbour.
\end{enumerate}

\begin{proposition}\label{prop:fam90}
Put $X_{90}^{(0)}=X_{90}$. For $t\geq0$ let
$X_{90}^{(t+1)}=R_{42}\cdot X_{90}^{(t)}$ be the dot product in which
$ab$ and $cd$ are removed from a new copy of $R_{42}$, the vertices
$x=0$ and $y=8$ of the left shore of $X_{90}^{(t)}$ are deleted, and
$a,b,c,d$ are joined to the vertices $4,6,3,34$ of that shore, in
this order. For every $t\geq0$ the graph $X_{90}^{(t)}$ is a
hypohamiltonian permutation snark of order $90+40t$ with girth $5$,
no $6$-cycle, cyclic edge-connectivity $4$ and colouring defect $5$,
and the decagon $C_R$ is a one-sided core of $X_{90}^{(t)}$ and the
core of an optimal array.
\end{proposition}

\begin{proof}
We use induction on $t$. The case $t=0$ is contained in
Theorem~\ref{thm:examples} and Proposition~\ref{prop:completion}. Let
$B=X_{90}^{(t)}$ have the stated properties, and put
$N=R_{42}\cdot B=X_{90}^{(t+1)}$. The left shore of $B$ is a copy of
$R_{42}^{\circ}$, by the definition of $X_{90}$ for $t=0$ and by the
preceding step for $t\geq1$; we name its vertices by their numbers in
$R_{42}$. None of the vertices $0,8,4,6,3,34$ is one of $a,b,c,d$, so
each of them has the same neighbours in $B$ as in $R_{42}$. The rims
of $B$ contain the opened rims of its left shore, by
Section~\ref{sec:rims} for $t=0$ and by Section~\ref{sec:block} for
$t\geq1$, so the edge $xy$ is a spoke of $B$ by (R1). By Section~\ref{sec:block}, $N$ is a
permutation snark with $\lambda_c(N)=4$. It is hypohamiltonian by
(R2) and Lemma~\ref{lem:hypojoin}, and its order is $42+|V(B)|-2$.

We show that every cycle $Z$ of $N$ that meets both shores has length
at least $9$. Let $a',b',c',d'$ be the vertices $4,6,3,34$ of $B$. In
the left shore of $N$, a path between $a$ and $b$ or between $c$ and
$d$ has length at least $4$, because $R_{42}$ has girth $5$, and the
other distances between these four vertices are given in (R3).
If $Z$ contains all four joining edges, it also contains two disjoint
paths of the left shore that join $a,b,c,d$ in pairs, of total length
at least $8$, and two paths of the right shore; its length is at
least $14$. Otherwise $Z$ consists of two joining edges, a path $L$
of the left shore and a path $L'$ of the right shore. If the joining
edges are $aa'$ and $bb'$, then $L$ has length at least $4$, and
$L'$ has length at least $3$, because $L'$ and the path $a'xb'$ form
a cycle of $B$. The same holds for $cc'$ and $dd'$. If the joining
edges are $aa'$ and $cc'$, or $bb'$ and $cc'$, or $bb'$ and $dd'$,
then $L$ has length at least $5$ by (R3), and $L'$ has length at
least $2$, because its two ends are distinct and non-adjacent; an
edge $a'c'$, for instance, would lie on the $4$-cycle $a'xyc'$ of
$B$. In the remaining case the joining edges are $aa'$ and $dd'$, and
$L$ has length at least $3$. The path $L'$ joins $a'=4$ to $d'=34$
and forms a cycle of $B$ with the path $a'xyd'$. By (R4) its length
is at least $3$, and a path of length $3$ would give a hexagon of
$B$. Hence $L'$ has length at least $4$. In all cases $Z$ has length
at least~$9$.

Consequently every cycle of $N$ of length at most $8$ lies in one of
the two shores. The shores are hexagon-free by (R3) and by the
induction hypothesis, and the left shore contains a pentagon. Hence
$N$ has girth $5$ and no hexagon, and $\df(N)\geq4$.

Suppose that $N$ had a $3$-array with four uncovered edges. As in
Section~\ref{sec:verification}, its core would be an octagon, and
this octagon lies in one shore. If it lies in the right shore,
Lemma~\ref{lem:project}(ii) gives a $3$-array of $B$ with four
uncovered edges, contrary to $\df(B)=5$. If it lies in the left
shore, Lemma~\ref{lem:project}(ii) gives a $3$-array of $R_{42}$ with
the same octagonal core. The left shore is the graph
$R_{42}^{\circ}$, which is also the left shore of $X_{90}$; by the
table of Section~\ref{sec:verification} all vertices of the octagon
have the same origin, and the argument given there leads to a
$3$-array of the Petersen graph with four uncovered edges, which does
not exist. Hence $\df(N)\geq5$.

The decagon $C_R$ lies in the right shore of $X_{90}$, and the two
vertices deleted in each step belong to the left shore of the snark
constructed before. Hence $C_R$ is a cycle of the right shore of $N$,
and by the induction hypothesis and Corollary~\ref{cor:rightshore} it
is a one-sided core of $N$. An array with a decagonal core leaves
five edges uncovered. Therefore $\df(N)=5$, and the arrays with core
$C_R$ are optimal.
\end{proof}

\subsection{Replacing a negator}\label{sec:negfamilies}

Let $n\in\{130,194\}$. The deletion of the vertices of $D_0$ from
$X_n$ leaves a $5$-pole $M_n$, which consists of the vertices $p$,
$q$, $w_0,\ldots,w_3$ and of the negators $D_1$, $D_2$ and $D_3$. It
has $99$ vertices for $n=130$ and $147$ vertices for $n=194$. Its
dangling edges are attached at the vertices $w_0$, $\hat b_1$, $w_3$,
$\hat a_3$ and $s_2$, which in $X_n$ are joined to the vertices
$a_0$, $\hat a_0$, $b_0$, $\hat b_0$ and $s_0$ of $D_0$. We denote
these dangling edges by $e_a$, $e_{\hat a}$, $e_b$, $e_{\hat b}$ and
$e_s$, in this order.

A \emph{marked path} of a snark $Y$ is a path $R=(x,y,z)$ of $Y$
together with a choice of names $a,\hat a$ for the two neighbours of
$x$ other than $y$ and of names $b,\hat b$ for the two neighbours of
$z$ other than $y$; the third neighbour of $y$ is denoted by $s$. For
a marked path $R$ we write $X_n\langle Y-R\rangle$ for the cubic
graph obtained from $M_n$ and the negator $Y-R$ by attaching the
dangling edges $e_a$, $e_{\hat a}$, $e_b$, $e_{\hat b}$, $e_s$ of
$M_n$ to the vertices $a$, $\hat a$, $b$, $\hat b$, $s$ of $Y-R$.
This is the graph that the construction of Section~\ref{sec:new}
forms from the four negators $Y-R$, $D_1$, $D_2$ and $D_3$, and it is
$X_n$ itself when $Y-R$ is $D_0$. It has no proper
$3$-edge-colouring. This is the result quoted in
Section~\ref{sec:new}, and it also follows from the proof of
Lemma~\ref{lem:project}(i), whose second paragraph derives a
contradiction as soon as each of the four negators has exactly one
monochromatic pair of dangling edges.

We say that a path of a $5$-pole \emph{joins} two of its dangling
edges if the ends of the path are the two vertices at which these
edges are attached. The following properties of $M_{130}$ and
$M_{194}$ were verified by computer, the first four by the dynamic
programmes of Sections~\ref{sec:deletions} and~\ref{sec:opposite}. In
(M1)--(M4), $a'$ stands for either of $a,\hat a$ and $b'$ for either
of $b,\hat b$.
\begin{enumerate}
\item[(M1)] For each choice of $a'$ and $b'$, the pole $M_n$ has a
proper $3$-edge-colouring in which $e_{a'}$, $e_{b'}$ and $e_s$ have
the same colour and the other two dangling edges have the other two
colours.
\item[(M2)] For each choice of $a'$ and $b'$, the pole $M_n$ has a
Hamiltonian path that joins $e_{a'}$ and $e_{b'}$.
\item[(M3)] For each $b'$, the vertices of $M_n$ are covered by two
disjoint paths, of which one joins $e_a$ and $e_{\hat a}$ and the
other joins $e_s$ and $e_{b'}$. For each $a'$, they are covered by
two disjoint paths, of which one joins $e_b$ and $e_{\hat b}$ and the
other joins $e_s$ and $e_{a'}$.
\item[(M4)] For every vertex $v$ of $M_n$, at least one of the
following three statements holds. The vertices of $M_n-v$ are covered
by two disjoint paths, of which one joins $e_a$ and $e_{\hat a}$ and
the other joins $e_b$ and $e_{\hat b}$. The graph $M_n-v$ has a
Hamiltonian path that joins $e_s$ and $e_a$ and another that joins
$e_s$ and $e_{\hat a}$. The graph $M_n-v$ has a Hamiltonian path that
joins $e_s$ and $e_b$ and another that joins $e_s$ and $e_{\hat b}$.
\item[(M5)] The pole $M_n$ contains a pentagon. The distances in $M_n$ between the vertices at which two
dangling edges are attached are as follows.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
 & $e_ae_{\hat a}$ & $e_ae_b$ & $e_ae_{\hat b}$ & $e_ae_s$
 & $e_{\hat a}e_b$ & $e_{\hat a}e_{\hat b}$ & $e_{\hat a}e_s$
 & $e_be_{\hat b}$ & $e_be_s$ & $e_{\hat b}e_s$\\
\midrule
$M_{130}$ & $4$ & $3$ & $8$ & $6$ & $7$ & $8$ & $8$ & $5$ & $5$ & $10$\\
$M_{194}$ & $4$ & $3$ & $7$ & $5$ & $7$ & $9$ & $9$ & $4$ & $6$ & $8$\\
\bottomrule
\end{tabular}
\end{center}
\item[(M6)] In $X_{194}$ the edges $e_a$, $e_{\hat a}$, $e_{\hat b}$
and $e_s$ are rim edges and $e_b$ is a spoke. The rims of $X_{194}$
meet $M_{194}$ in a path that joins $e_a$ and $e_{\hat a}$ and in a
path that joins $e_{\hat b}$ and $e_s$, and the second path contains
the vertex $w_3$ at which $e_b$ is attached. In $X_{130}$ the edges
$e_{\hat a}$, $e_b$, $e_{\hat b}$ and $e_s$ are rim edges and $e_a$
is a spoke. The rims of $X_{130}$ meet $M_{130}$ in a path that joins
$e_b$ and $e_{\hat b}$ and in a path that joins $e_{\hat a}$ and
$e_s$, and the second path contains the vertex $w_0$ at which $e_a$
is attached.
\end{enumerate}

\begin{lemma}\label{lem:transfer}
Let $n\in\{130,194\}$, let $Y$ be a snark with a marked path $R$, and
let $\mathcal Y$ be a $3$-array of $Y$ that simply covers the seven
edges incident with $x$, $y$ or $z$. Then $X_n\langle Y-R\rangle$ has
a $3$-array that agrees with $\mathcal Y$ on the edges of $Y-R$ and
simply covers every other edge.
\end{lemma}

\begin{proof}
Let $i$, $j$ and $k$ be the labels of $xy$, $yz$ and $ys$ in
$\mathcal Y$; they are the three singletons. The edges $xa$ and
$x\hat a$ carry the labels $j$ and $k$ in some order, and the edges
$zb$ and $z\hat b$ carry the labels $i$ and $k$. Let $a'$ and $b'$ be
the vertices for which $xa'$ and $zb'$ have label $k$. By (M1) and a
permutation of the colours, $M_n$ has a proper $3$-edge-colouring in
which $e_{a'}$, $e_{b'}$ and $e_s$ have colour $k$, the other of
$e_a,e_{\hat a}$ has colour $j$, and the other of $e_b,e_{\hat b}$
has colour $i$. Each dangling edge of $M_n$ then has the label that
$\mathcal Y$ gives to the edge which joins the same vertex of $Y-R$
to $x$, $y$ or $z$. The labels of $\mathcal Y$ on $Y-R$ and the
colours on $M_n$, used as singleton labels, therefore define a
$3$-array of $X_n\langle Y-R\rangle$ with the required properties.
\end{proof}

\begin{corollary}\label{cor:inner}
Let $n$, $Y$ and $R$ be as in Lemma~\ref{lem:transfer}, and let $C$ be
a subgraph of $Y-R$. Then $C$ is the core of a $3$-array of
$X_n\langle Y-R\rangle$ with prescribed labels on its edges if and
only if it is the core of a $3$-array of $Y$ with the same labels. In
particular, a cycle of $Y-R$ is a one-sided core of
$X_n\langle Y-R\rangle$ if and only if it is a one-sided core of $Y$.
\end{corollary}

\begin{proof}
A $3$-array of $Y$ with core $C$ simply covers the seven edges at
$x$, $y$ and $z$. The two implications are therefore
Lemma~\ref{lem:project}(i) and Lemma~\ref{lem:transfer}.
\end{proof}

\begin{lemma}\label{lem:rimsub}
Let $Y$ be a snark with a permutation $2$-factor and with a marked
path $R$.
\begin{enumerate}
\item If $xy$ is a spoke of $Y$ and $yz$ and $z\hat b$ are rim edges,
then $X_{194}\langle Y-R\rangle$ is a permutation snark.
\item If $xy$ and $x\hat a$ are rim edges of $Y$ and $yz$ is a spoke,
then $X_{130}\langle Y-R\rangle$ is a permutation snark.
\end{enumerate}
In both cases each rim of the new snark is composed of a path that
remains of a rim of $Y$ and of one of the two paths in which the rims
of $X_n$ meet $M_n$.
\end{lemma}

\begin{proof}
(i) Let $Z_1$ be the rim of $Y$ through $x$ and $Z_2$ the rim through
$y$ and $z$. The neighbours of $x$ on $Z_1$ are $a$ and $\hat a$. On
$Z_2$ the neighbours of $y$ are $z$ and $s$ and those of $z$ are $y$
and $\hat b$, and $b$ lies on $Z_1$. Thus $Z_1-x$ is a path of $Y-R$
from $a$ to $\hat a$ that passes through $b$, and $Z_2-\{y,z\}$ is a
path from $\hat b$ to $s$. By (M6) the edges $e_a$, $e_{\hat a}$,
$e_{\hat b}$ and $e_s$ join these two paths and the two paths in
which the rims of $X_{194}$ meet $M_{194}$ to two disjoint cycles
through all vertices of $X_{194}\langle Y-R\rangle$. An edge outside
these two cycles is a spoke of $X_{194}$ in $M_{194}$, a spoke of $Y$
in $Y-R$, or the edge $e_b$, and in each case it joins one cycle to
the other. Hence both cycles are induced. Since
$X_{194}\langle Y-R\rangle$ has no proper $3$-edge-colouring, it is a
permutation snark \citep[Section~1]{MS19}.

(ii) Let $Z_1$ be the rim of $Y$ through $x$ and $y$ and $Z_2$ the
rim through $z$. Now $Z_2-z$ is a path from $b$ to $\hat b$ that
passes through $a$, and $Z_1-\{x,y\}$ is a path from $\hat a$ to $s$.
By (M6) the edges $e_{\hat a}$, $e_b$, $e_{\hat b}$ and $e_s$ join
them and the two rim paths of $M_{130}$ to two disjoint cycles, and
the rest of the argument is the same, with $e_a$ in the place of
$e_b$.
\end{proof}

\begin{lemma}\label{lem:shortcross}
Let $n\in\{130,194\}$, let $Y$ be a snark with a marked path $R$, and
let $Z$ be a cycle of $X_n\langle Y-R\rangle$ that contains vertices
of both $M_n$ and $Y-R$. If $Z$ contains $e_a$ and $e_b$ and no other
dangling edge of $M_n$, then its length is at least
$d_{Y-R}(a,b)+5$. In every other case its length is at least $9$.
\end{lemma}

\begin{proof}
The cycle $Z$ contains two or four of the five dangling edges of
$M_n$, and between them it runs alternately along paths of $M_n$ and
paths of $Y-R$. In $Y-R$ the distance between $a$ and $\hat a$ is at
least $3$, because a path of $Y-R$ between them forms a cycle of $Y$
with the path $ax\hat a$; the same holds for $b$ and $\hat b$. The
vertex $s$ is distinct from and non-adjacent to each of
$a,\hat a,b,\hat b$, because $Y$ has neither a triangle nor a
$4$-cycle through $y$. The vertices $a,\hat a$ are distinct from
$b,\hat b$ for the same reason.

Suppose that $Z$ contains exactly two dangling edges. By (M5) and the
distances just found, the length of $Z$ is at least $2+4+3$ for the
pairs $\{e_a,e_{\hat a}\}$ and $\{e_b,e_{\hat b}\}$, at least $2+5+2$
for a pair that contains $e_s$, at least $2+7+1$ for the pairs
$\{e_a,e_{\hat b}\}$, $\{e_{\hat a},e_b\}$ and
$\{e_{\hat a},e_{\hat b}\}$, and at least $2+3+d_{Y-R}(a,b)$ for the
pair $\{e_a,e_b\}$. If $Z$ contains four dangling edges, then it
contains two disjoint paths of $M_n$ that join them in two pairs. By
(M5) the two distances add up to at least $8$, since every pair other
than $\{e_a,e_b\}$ has distance at least $4$ and every pair disjoint
from $\{e_a,e_b\}$ has distance at least $8$. With the four dangling
edges and two paths of $Y-R$ the length of $Z$ is at least $14$.
\end{proof}

\begin{lemma}\label{lem:cyc5}
Let $n\in\{130,194\}$, and let $Y$ be a cyclically $5$-edge-connected
snark with a marked path $R$. If $X_n\langle Y-R\rangle$ has girth at
least $5$, then it has no cycle-separating edge-cut with fewer than
five edges.
\end{lemma}

\begin{proof}
Put $N=X_n\langle Y-R\rangle$, $V_Y=V(Y)\setminus\{x,y,z\}$ and
$V_M=V(M_n)$, and for a set $S$ of vertices of a graph $F$ let
$\delta_F(S)$ be the number of edges of $F$ with exactly one end in
$S$. In a cubic graph, a set of $r\geq1$ vertices that induces a
forest with $c$ components has $r+2c$ edges leaving it. Hence a set
with at most four edges leaving it that induces a forest has at most
two vertices.

We claim that a set $S\subseteq V_Y$ with $\delta_N(S)\leq4$ has at
most two vertices. The edges that leave $S$ in $N$ correspond to the
edges that leave $S$ in $Y$, so $\delta_Y(S)\leq4$. The complement of
$S$ in $Y$ contains $x$, $y$ and $z$, and by the remark above it
induces a subgraph with a cycle. Since $Y$ is cyclically
$5$-edge-connected, $S$ induces a forest, and so $|S|\leq2$. The same
argument, with $X_n$ in the place of $Y$ and $V(D_0)$ in the place of
$\{x,y,z\}$, shows that a set $S\subseteq V_M$ with
$\delta_N(S)\leq4$ has at most two vertices; by
Section~\ref{sec:verification}, $X_n$ is cyclically
$5$-edge-connected.

Now let $W$ be a set of vertices of $N$ with $\delta_N(W)\leq4$, and
let $W'$ be its complement. The function $\delta_N$ is submodular and
$\delta_N(V_Y)=5$, so
\[
 \delta_N(W\cap V_Y)+\delta_N(W'\cap V_M)
 =\delta_N(W\cap V_Y)+\delta_N(W\cup V_Y)\leq9 .
\]
Hence one of the sets $W\cap V_Y$ and $W'\cap V_M$ has at most four
edges leaving it and therefore at most two vertices. The same holds
for one of the sets $W'\cap V_Y$ and $W\cap V_M$. Each of $V_Y$ and
$V_M$ has more than four vertices, so the two small sets are either
$W\cap V_Y$ and $W\cap V_M$ or $W'\cap V_M$ and $W'\cap V_Y$. Thus
$W$ or $W'$ has at most four vertices and induces a forest, because
$N$ has girth at least $5$. The edges that leave $W$ therefore do not
form a cycle-separating cut.
\end{proof}

\begin{lemma}\label{lem:hyposub}
Let $n\in\{130,194\}$, and let $Y$ be a hypohamiltonian snark with a
marked path $R$. Then $X_n\langle Y-R\rangle$ is hypohamiltonian.
\end{lemma}

\begin{proof}
Put $N=X_n\langle Y-R\rangle$. A Hamiltonian path of $Y-R$ or of
$M_n$, and a pair of disjoint paths that cover one of these graphs,
will be combined along the dangling edges of $M_n$; a path of $Y-R$
with an end at $a$ continues along $e_a$, and similarly for the other
four vertices.

Let $v$ be a vertex of $Y-R$, and let $Z$ be a Hamiltonian cycle of
$Y-v$. It contains two of the three edges at $y$. If $Z$ contains
$xy$ and $yz$, then it contains a path $a'xyzb'$, and $Z-\{x,y,z\}$
is a Hamiltonian path of $Y-R-v$ from $a'$ to $b'$. With the path of
(M2) that joins $e_{a'}$ and $e_{b'}$ it forms a Hamiltonian cycle of
$N-v$. If $Z$ contains $xy$ and $ys$ and avoids $yz$, then it
contains the paths $a'xys$ and $bz\hat b$, and $Z-\{x,y,z\}$ consists
of two disjoint paths, one from $s$ to one of $b,\hat b$ and one from
the other of these two vertices to $a'$. With the two paths of (M3)
that join $e_b$ to $e_{\hat b}$ and $e_s$ to $e_{a'}$ they form a
Hamiltonian cycle of $N-v$. If $Z$ contains $yz$ and $ys$ and avoids
$xy$, the same argument applies with the roles of $x$ and $z$
exchanged, and uses the other pair of paths in (M3).

Let $v$ be a vertex of $M_n$. Suppose that the first statement of
(M4) holds for $v$. In a Hamiltonian cycle of $Y-y$ the vertices $x$
and $z$ have degree $2$, so the cycle contains the paths $ax\hat a$
and $bz\hat b$, and the deletion of $x$ and $z$ leaves two disjoint
paths that cover $Y-R$, each from one of $a,\hat a$ to one of
$b,\hat b$. With the two paths of $M_n-v$ they form a Hamiltonian
cycle of $N-v$. Suppose that the second statement holds. A
Hamiltonian cycle of $Y-z$ contains a path $a'xys$, because $y$ has
degree $2$ in $Y-z$, and the deletion of $x$ and $y$ leaves a
Hamiltonian path of $Y-R$ from $a'$ to $s$. With the Hamiltonian path
of $M_n-v$ that joins $e_s$ and $e_{a'}$ it forms a Hamiltonian cycle
of $N-v$. If the third statement holds, a Hamiltonian cycle of $Y-x$
gives a Hamiltonian cycle of $N-v$ in the same way.

Thus every vertex-deleted subgraph of $N$ has a Hamiltonian cycle.
The graph $N$ itself has none, because it has no proper
$3$-edge-colouring.
\end{proof}

The step that generates the families deletes a path of the pole
$M_n$ itself. Let $R^*$ be the path $(x,y,z)=(b_2,w_1,a_1)$ of
$M_n$, so that $s=q$, and mark it as in the following table, in which
vertices are given by their numbers in the parent from which $D_1$
and $D_2$ are cut.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$n$ & $a$ & $\hat a$ & $b$ & $\hat b$\\
\midrule
$130$ & $30$ in $D_2$ & $25$ in $D_2$ & $6$ in $D_1$ & $14$ in $D_1$\\
$194$ & $14$ in $D_2$ & $21$ in $D_2$ & $46$ in $D_1$ & $36$ in $D_1$\\
\bottomrule
\end{tabular}
\end{center}
The following facts were verified on $X_{130}$ and $X_{194}$.
\begin{enumerate}
\item[(S1)] None of the seven vertices $x,y,z,a,\hat a,b,\hat b$ is
one of the five vertices at which the dangling edges of $M_n$ are
attached.
\item[(S2)] In $X_{194}$ the edges $xy$ and $zb$ are spokes, and the
other five edges at $x$, $y$ and $z$ are rim edges. In $X_{130}$ the
edges $yz$ and $xa$ are spokes, and the other five edges at $x$, $y$
and $z$ are rim edges.
\item[(S3)] In $M_n-\{x,y,z\}$ the distance between $a$ and $b$ is
$6$ for $n=130$ and $5$ for $n=194$.
\end{enumerate}

\begin{proposition}\label{prop:fam5}
For $n\in\{130,194\}$ put $X_n^{(0)}=X_n$, and for $t\geq0$ let
\[
 X_n^{(t+1)}=X_n\langle X_n^{(t)}-R^*\rangle,
\]
where $R^*$ is taken in the copy of $M_n$ that was added last, and in
$M_n\subseteq X_n$ for $t=0$. Put $X_{154}^{(0)}=X_{154}$, let
\[
 X_{154}^{(1)}=X_{130}\langle X_{154}-R_0\rangle
\]
for the path $R_0=(v_{75},v_{76},u_6)$ of $X_{154}$ marked by
$(a,\hat a,b,\hat b)=(u_{46},v_{74},u_7,u_5)$, and for $t\geq1$ let
$X_{154}^{(t+1)}=X_{130}\langle X_{154}^{(t)}-R^*\rangle$ with $R^*$
in the copy of $M_{130}$ that was added last. For every $t\geq0$ the
following holds.
\begin{enumerate}
\item The graph $X_{130}^{(t)}$ is a hypohamiltonian permutation
snark of order $130+96t$ with girth $5$, no $6$-cycle, cyclic
edge-connectivity $5$ and colouring defect $4$.
\item The graph $X_{154}^{(t)}$ is a hypohamiltonian permutation
snark of order $154+96t$ with girth $5$, no $6$-cycle, cyclic
edge-connectivity $5$ and colouring defect $4$, and the octagon
$C_{154}$ is a one-sided core of $X_{154}^{(t)}$ and the core of an
optimal array.
\item The graph $X_{194}^{(t)}$ is a hypohamiltonian permutation
snark of order $194+144t$ with girth $5$, no $6$-cycle, cyclic
edge-connectivity $5$ and colouring defect $5$, and the decagon $C_R$
is a one-sided core of $X_{194}^{(t)}$ and the core of an optimal
array.
\end{enumerate}
\end{proposition}

\begin{proof}
We use induction on $t$. The case $t=0$ is contained in
Theorem~\ref{thm:examples} and Proposition~\ref{prop:completion}. In
the induction step let $Y$ be the snark constructed before, let $R$
be the marked path deleted from it, and put
$N=X_n\langle Y-R\rangle$, where $n$ is $130$ in (i) and (ii) and
$194$ in (iii). In addition to the stated properties we assume that,
for $R=R^*$, an edge of the copy of $M_n$ that contains $R^*$ is a
rim edge of $Y$ precisely when it is a rim edge of $X_n$; this is
trivial for $Y=X_n$.

\emph{Rims.} For $R=R^*$, all edges at $x$, $y$ and $z$ lie in the
copy of $M_n$ by (S1), and by (S2) and the additional assumption the
pair $Y,R$ satisfies the hypothesis of Lemma~\ref{lem:rimsub}(i) for
$n=194$ and of Lemma~\ref{lem:rimsub}(ii) for $n=130$. The path $R_0$
of $X_{154}$ satisfies the hypothesis of
Lemma~\ref{lem:rimsub}(ii): the edges $v_{75}v_{76}$ and
$v_{75}v_{74}$ are rim edges, and $v_{76}u_6$ is a spoke because
$\pi(6)=76$. By Lemma~\ref{lem:rimsub}, $N$ is a permutation snark,
and the additional assumption holds for $N$ and the new copy of
$M_n$.

\emph{Short cycles.} The vertices $a$ and $b$ are non-adjacent: for
$R=R^*$ this follows from (S3), because an edge of $Y$ between two
vertices of the copy of $M_n$ is an edge of $M_n$, and for $R=R_0$
the vertices $u_{46}$ and $u_7$ are non-consecutive on one rim. By
Lemma~\ref{lem:shortcross} every cycle of $N$ that meets both $M_n$
and $Y-R$ has length at least $7$. Both $Y$ and $X_n$ have girth $5$
and are hexagon-free, and $M_n$ contains a pentagon by (M5), so $N$ has girth
$5$ and no hexagon. In particular $\df(N)\geq4$.

\emph{Connectivity and Hamiltonian cycles.} The snarks $Y$ and $X_n$
are cyclically $5$-edge-connected, so $\lambda_c(N)\geq5$ by
Lemma~\ref{lem:cyc5}, and $\lambda_c(N)=5$ because $N$ has girth $5$.
By Lemma~\ref{lem:hyposub}, $N$ is hypohamiltonian. Its order is
$|V(M_n)|+|V(Y)|-3$.

\emph{Defect $4$.} In (i) and (ii) we use the octagon $C_Q$ of the
negator $D_0$ of $X_{130}$ and the octagon $C_{154}$ of
$X_{154}-R_0$. Every later step deletes a path of the copy of
$M_{130}$ that was added last, so the octagon is a cycle of $Y-R$ in
every step. By Proposition~\ref{prop:completion} and
Corollary~\ref{cor:inner}, $C_Q$ is the core of an array of $N$ in
(i), and $C_{154}$ is a one-sided core of $N$ in (ii). These arrays
leave four edges uncovered. Hence $\df(N)=4$, and the arrays with
core $C_{154}$ are optimal.

\emph{Defect $5$.} In (iii) we have $R=R^*$. A path of $Y-R$ from $a$
to $b$ that stays in the copy of $M_{194}$ has length at least $5$ by
(S3). Every other path from $a$ to $b$ leaves this copy along one
dangling edge and returns along another. By (S1) it contains an edge
before the first of them and an edge after the second, and between
them an edge outside the copy, so its length is at least $5$ as well.
By Lemma~\ref{lem:shortcross} every cycle of $N$ of length at most
$8$ lies in $Y-R$ or in $M_{194}$. Suppose that $N$ had a $3$-array
with four uncovered edges. As in Section~\ref{sec:verification}, its
core would be an octagon. If this octagon lies in $Y-R$,
Lemma~\ref{lem:project}(i) gives a $3$-array of $Y$ with four
uncovered edges, contrary to $\df(Y)=5$. Otherwise it is an octagon
of $X_{194}$ that lies in $M_{194}$; by
Section~\ref{sec:verification} it lies in one of $D_1,D_2,D_3$ and
its vertices have the same origin. Lemma~\ref{lem:project}(i) then
gives a $3$-array of $R_{50}$ with the same core, and the argument of
Section~\ref{sec:verification} leads to a $3$-array of the Petersen
graph with four uncovered edges, which does not exist. Hence
$\df(N)\geq5$. The decagon $C_R$ lies in the negator $D_0$ of
$X_{194}$ and therefore in $Y-R$ in every step. By
Proposition~\ref{prop:completion} and Corollary~\ref{cor:inner} it is
a one-sided core of $N$. An array with a decagonal core leaves five
edges uncovered, so $\df(N)=5$ and the arrays with core $C_R$ are
optimal.
\end{proof}

The snark $X_{130}^{(1)}$ has order $226$ and colouring defect $4$,
so it is different from the snark $X_{226}$ of
Theorem~\ref{thm:examples}.

\Needspace{8\baselineskip}
\begin{proof}[Proof of Theorems~\ref{thm:family} and~\ref{thm:onesided}]
The four families of Theorem~\ref{thm:family} are, in the order
(i)--(iv), the snarks $G_t$ of Section~\ref{sec:iteration}, the
snarks $X_{90}^{(t)}$ (Proposition~\ref{prop:fam90}), and the snarks
$X_{130}^{(t)}$ and $X_{194}^{(t)}$ (Proposition~\ref{prop:fam5}).
The four families of Theorem~\ref{thm:onesided} are, in the same
order, $X_{82}^{(t)}$ (Proposition~\ref{prop:fam82}), $X_{90}^{(t)}$,
$X_{154}^{(t)}$ and $X_{194}^{(t)}$. Each of these last four snarks
has an optimal array whose core is a one-sided core, and by
Section~\ref{sec:completion} such an array extends to no Fulkerson
cover.
\end{proof}

\section{Conjectures}\label{sec:questions}

All snarks of Theorems~\ref{thm:main}--\ref{thm:onesided} have colouring defect $4$ or
$5$, and we know of no critical snark and of no permutation snark
with a larger colouring defect.

\begin{conjecturenn}[Colouring defect at most $5$]
Every critical, bicritical, hypohamiltonian or permutation snark has
colouring defect at most $5$.
\end{conjecturenn}

The statement for critical snarks contains the statements for
bicritical and for hypohamiltonian snarks. By
Theorem~\ref{thm:family} the bound $5$ would be best possible in each
of the four classes, for cyclic edge-connectivity $4$ and for cyclic
edge-connectivity $5$. A snark that violates the conjecture is
hexagon-free, because a critical snark with a $6$-cycle has defect
$3$ \citep[Corollary~1.5]{U26H}, and so does a permutation snark with
a $6$-cycle (Proposition~\ref{prop:permhex}).

Among the four classes, only the permutation snarks are not known to
consist of critical snarks. The paper~\bothcite[-1.2cm]{MS25} of
M\'a\v{c}ajov\'a and \v{S}koviera considers the problem whether every
permutation snark is critical. It reports that all permutation snarks
with fewer than $50$ vertices are bicritical, and it proves that the
existence of a non-critical permutation snark implies the existence
of a permutation snark whose order is congruent to $6$ modulo $8$
\citep[Section~1 and Theorem~1.1]{MS25}; whether a permutation snark
of such an order exists is an open problem
\citep[Section~4]{MS25}. We state the positive answer as a
conjecture, in two forms.

\begin{conjecturenn}[Criticality of permutation snarks]
Every permutation snark is critical. Equivalently, every permutation
snark is bicritical.
\end{conjecturenn}

The two assertions are equivalent as statements about all permutation
snarks. To see this, let $G$ be a permutation snark with rims $C_1$
and $C_2$, and let $x$ and $y$ be distinct vertices such that
$G-\{x,y\}$ has no proper $3$-edge-colouring. If $x$ lay on $C_1$ and
$y$ on $C_2$, the two rims would become paths with an even number of
vertices, and one colour on the remaining spokes together with the
other two colours used alternately along the two paths would be a
proper $3$-edge-colouring of $G-\{x,y\}$. Hence $x$ and $y$ lie on
one rim, say on $C_1$. If they are adjacent, then $G$ is not
critical. Otherwise $C_1-\{x,y\}$ consists of two paths; let $p$ be
the end of the first path that is adjacent to $y$, and let $q$ be the
end of the second path that is adjacent to $x$. Let $G'$ be the graph
obtained from $G$ by deleting the edges $py$ and $qx$ and adding the
edges $xy$ and $pq$. The two new edges and the remaining edges of
$C_1$ form a cycle through all vertices of $C_1$, and every other
edge of $G'$ at these vertices is a spoke of $G$. Thus $G'$ is a
cubic graph with a $2$-factor that consists of two induced cycles.
The graph $G'-\{x,y\}$ contains $G-\{x,y\}$, so neither
$G'-\{x,y\}$ nor $G'$ has a proper $3$-edge-colouring. Hence $G'$ is
a permutation snark, of the same order as $G$, that is not critical.

If every permutation snark is critical, then the permutation case of
the conjecture on defect at most $5$ is contained in the critical
case, and the same holds for the next conjecture, which concerns
arrays without a triply covered edge. A $3$-array $(M_1,M_2,M_3)$ is
\emph{regular} if $M_1\cap M_2\cap M_3=\varnothing$, and the
\emph{regular colouring defect} $\operatorname{rdf}(G)$ of a cubic
graph $G$ is the least number of uncovered edges of a regular
$3$-array; if $G$ has no regular $3$-array, one puts
$\operatorname{rdf}(G)=|E(G)|$. For every integer $d\ge4$ there is a
bridgeless cubic graph of colouring defect $4$ and regular colouring
defect at least $d$ \citep[Theorem~1.1]{KMNS26}, and it is asked in
\citep[Problem~5.1]{KMNS26} whether the two invariants can be
arbitrarily far apart for snarks.

\begin{conjecturenn}[Equality of the two defects]
For every critical, bicritical, hypohamiltonian or permutation snark
$G$,
\[
 \df(G)=\operatorname{rdf}(G).
\]
\end{conjecturenn}

In other words, each such snark has a regular optimal array. For each
of the four classes, the conjecture on defect at most $5$ implies
this one. Indeed, in a snark of defect at most $5$ the core of every
optimal array is a union of disjoint cycles
\citep[Theorem~2.11]{S15}, whereas both ends of a triply covered edge
have degree $3$ in the core. Every optimal array of such a snark is
therefore regular. In particular, the two defects agree for all
snarks of Theorems~\ref{thm:main}--\ref{thm:onesided}, for every
critical snark with a $6$-cycle and for every permutation snark with
a $6$-cycle, and the optimal arrays of Theorem~\ref{thm:onesided}
that extend to no Fulkerson cover are regular.

Every permutation snark has a regular $3$-array. In the Petersen
graph each edge lies in exactly two perfect matchings, so any three
distinct perfect matchings form a regular $3$-array. Every other
permutation snark is covered by four perfect matchings. This is
Theorem~3.12 of Fouquet and Vanherpe~\bothcite[-1.3cm]{FV09} and is proved
again in the preprint~\bothcite{U26M} on snarks with a $2$-factor
of two cycles. In a cover of a cubic graph by four perfect matchings,
each vertex is incident with one edge that lies in two of the
matchings and with two edges that lie in one of them. No edge lies in
three of the four matchings, so any three of them form a regular
$3$-array.

Covers by perfect matchings and by cycles were one reason for the
interest in the three conjectures that predict defect $3$.
A snark of defect at most $4$ is covered by five perfect matchings
\citep[Theorem~2.14]{S15}, and Steffen observed that his conjecture
would give such a cover for every hypohamiltonian snark. By
Theorem~1.2 of Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and
\v{S}koviera~\bothcite{KMNS25} a snark of defect $3$ other than the
Petersen graph is covered by four perfect matchings, and by
Theorem~1.2 of~\bothcite{U26O} it has an oriented five-cycle double
cover. These two theorems do not apply to the snarks of
Theorems~\ref{thm:main}--\ref{thm:onesided}, which are covered by four perfect matchings because they are
permutation snarks.

The least order of a counterexample to each of the conjectures that
predict defect $3$ remains to be determined.

\begin{problemnn}
Determine the least order of a critical snark of colouring defect
greater than $3$, and the least order of a hypohamiltonian snark of
colouring defect greater than $3$.
\end{problemnn}

Both numbers are at least $38$: by the computations reported in
\citep[Section~7 and Remark~7.3]{KMNS24}, all critical snarks of order
at most $36$ have defect $3$, and for hypohamiltonian snarks see also
\citep[Observation~4.2]{GZ18}. By
Theorem~\ref{thm:main} both are at most $58$.

\clearpage
\appendix
\section{Paths and cycles in the snark of order 26}\label{app:paths}

The two tables of this appendix supply the paths and cycles used in
Section~\ref{sec:hypo} to verify hypotheses (i) and (iii) of
Lemma~\ref{lem:hypojoin} for $H$. Vertices are named as in
Figure~\hyperlink{gp:fig:H}{1}, and each path or cycle is given by
the sequence of its vertices.
Table~\hyperlink{gp:tab:crosspaths}{2} contains a Hamiltonian path
of $\HH$ for each of the four pairs in (i). Each row of
Table~\hyperlink{gp:tab:deletioncycles}{3} contains a vertex $v$, its
image under the automorphism $\tau$, and a Hamiltonian cycle of
$H-v$ whose first edge, printed in orange, is $e$ or $f$.

\begin{table}[!ht]
\hypertarget{gp:tab:crosspaths}{}%
\raggedright
\fontsize{10}{14}\selectfont
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}cl@{}}
\toprule
Ends&Hamiltonian path in $H^{\circ}$\\
\midrule
$(a_{11},b_{10})$&$a_{11}\,a_{10}\,b_{4}\,b_{5}\,b_{6}\,b_{7}\,b_{8}\,a_{8}\,a_{9}\,b_{2}\,b_{3}\,a_{12}\,a_{0}\,a_{1}\,b_{11}\,b_{12}\,b_{0}\,b_{1}\,a_{7}\,a_{6}\,a_{5}\,a_{4}\,a_{3}\,a_{2}\,b_{9}\,b_{10}$\\
$(a_{11},b_{11})$&$a_{11}\,a_{10}\,b_{4}\,b_{5}\,b_{6}\,b_{7}\,a_{6}\,a_{7}\,b_{1}\,b_{0}\,a_{5}\,a_{4}\,b_{10}\,b_{9}\,b_{8}\,a_{8}\,a_{9}\,b_{2}\,b_{3}\,a_{12}\,a_{0}\,a_{1}\,a_{2}\,a_{3}\,b_{12}\,b_{11}$\\
$(a_{12},b_{10})$&$a_{12}\,a_{0}\,b_{5}\,b_{4}\,b_{3}\,b_{2}\,a_{9}\,a_{10}\,a_{11}\,b_{6}\,b_{7}\,a_{6}\,a_{5}\,a_{4}\,a_{3}\,a_{2}\,a_{1}\,b_{11}\,b_{12}\,b_{0}\,b_{1}\,a_{7}\,a_{8}\,b_{8}\,b_{9}\,b_{10}$\\
$(a_{12},b_{11})$&$a_{12}\,a_{0}\,b_{5}\,b_{4}\,b_{3}\,b_{2}\,a_{9}\,a_{10}\,a_{11}\,b_{6}\,b_{7}\,a_{6}\,a_{5}\,a_{4}\,b_{10}\,b_{9}\,b_{8}\,a_{8}\,a_{7}\,b_{1}\,b_{0}\,b_{12}\,a_{3}\,a_{2}\,a_{1}\,b_{11}$\\
\bottomrule
\end{tabular}
\caption{Hamiltonian paths of $H^\circ$ for the four pairs of Lemma~\ref{lem:hypojoin}(i).}
\end{table}
\ifnum\value{table}=2\relax\else
  \PackageError{graph-puzzles}{Check references to tab:crosspaths}{}\fi
\begin{table}[!ht]
\hypertarget{gp:tab:deletioncycles}{}%
\raggedright
\fontsize{10}{14}\selectfont
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}ccl@{}}
\toprule
$v$&$\tau(v)$&Hamiltonian cycle in $H-v$\\
\midrule
$a_{0}$&$a_{1}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,b_{3}\,b_{4}\,b_{5}\,b_{6}\,b_{7}\,a_{6}\,a_{5}\,b_{0}\,b_{12}\,b_{11}\,a_{1}\,a_{2}\,a_{3}\,a_{4}\,b_{10}\,b_{9}\,b_{8}\,a_{8}\,a_{7}\,b_{1}\,b_{2}\,a_{9}\,a_{10}\,a_{11}$\\
$b_{0}$&$b_{2}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,a_{0}\,a_{1}\,b_{11}\,b_{12}\,a_{3}\,a_{2}\,b_{9}\,b_{10}\,a_{4}\,a_{5}\,a_{6}\,a_{7}\,b_{1}\,b_{2}\,b_{3}\,b_{4}\,b_{5}\,b_{6}\,b_{7}\,b_{8}\,a_{8}\,a_{9}\,a_{10}\,a_{11}$\\
$b_{7}$&$b_{8}$&$\textcolor{matchtwo}{b_{10}\,b_{11}}\,a_{1}\,a_{0}\,a_{12}\,b_{3}\,b_{4}\,b_{5}\,b_{6}\,a_{11}\,a_{10}\,a_{9}\,b_{2}\,b_{1}\,b_{0}\,b_{12}\,a_{3}\,a_{2}\,b_{9}\,b_{8}\,a_{8}\,a_{7}\,a_{6}\,a_{5}\,a_{4}\,b_{10}$\\
$a_{7}$&$a_{7}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,a_{0}\,a_{1}\,b_{11}\,b_{10}\,a_{4}\,a_{5}\,a_{6}\,b_{7}\,b_{6}\,b_{5}\,b_{4}\,b_{3}\,b_{2}\,b_{1}\,b_{0}\,b_{12}\,a_{3}\,a_{2}\,b_{9}\,b_{8}\,a_{8}\,a_{9}\,a_{10}\,a_{11}$\\
$b_{5}$&$a_{2}$&$\textcolor{matchtwo}{b_{10}\,b_{11}}\,a_{1}\,a_{0}\,a_{12}\,b_{3}\,b_{4}\,a_{10}\,a_{11}\,b_{6}\,b_{7}\,a_{6}\,a_{7}\,b_{1}\,b_{2}\,a_{9}\,a_{8}\,b_{8}\,b_{9}\,a_{2}\,a_{3}\,b_{12}\,b_{0}\,a_{5}\,a_{4}\,b_{10}$\\
$b_{1}$&$b_{1}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,a_{0}\,b_{5}\,b_{6}\,b_{7}\,b_{8}\,b_{9}\,b_{10}\,a_{4}\,a_{3}\,a_{2}\,a_{1}\,b_{11}\,b_{12}\,b_{0}\,a_{5}\,a_{6}\,a_{7}\,a_{8}\,a_{9}\,b_{2}\,b_{3}\,b_{4}\,a_{10}\,a_{11}$\\
$a_{5}$&$a_{9}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,a_{0}\,b_{5}\,b_{6}\,b_{7}\,a_{6}\,a_{7}\,b_{1}\,b_{0}\,b_{12}\,b_{11}\,a_{1}\,a_{2}\,a_{3}\,a_{4}\,b_{10}\,b_{9}\,b_{8}\,a_{8}\,a_{9}\,b_{2}\,b_{3}\,b_{4}\,a_{10}\,a_{11}$\\
$a_{6}$&$a_{8}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,a_{0}\,a_{1}\,b_{11}\,b_{12}\,a_{3}\,a_{2}\,b_{9}\,b_{10}\,a_{4}\,a_{5}\,b_{0}\,b_{1}\,a_{7}\,a_{8}\,b_{8}\,b_{7}\,b_{6}\,b_{5}\,b_{4}\,b_{3}\,b_{2}\,a_{9}\,a_{10}\,a_{11}$\\
$b_{10}$&$a_{11}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,a_{0}\,b_{5}\,b_{6}\,b_{7}\,a_{6}\,a_{7}\,b_{1}\,b_{0}\,a_{5}\,a_{4}\,a_{3}\,b_{12}\,b_{11}\,a_{1}\,a_{2}\,b_{9}\,b_{8}\,a_{8}\,a_{9}\,b_{2}\,b_{3}\,b_{4}\,a_{10}\,a_{11}$\\
$b_{9}$&$b_{6}$&$\textcolor{matchtwo}{b_{10}\,b_{11}}\,b_{12}\,b_{0}\,a_{5}\,a_{6}\,b_{7}\,b_{8}\,a_{8}\,a_{7}\,b_{1}\,b_{2}\,a_{9}\,a_{10}\,a_{11}\,b_{6}\,b_{5}\,b_{4}\,b_{3}\,a_{12}\,a_{0}\,a_{1}\,a_{2}\,a_{3}\,a_{4}\,b_{10}$\\
$b_{12}$&$b_{3}$&$\textcolor{matchtwo}{b_{10}\,b_{11}}\,a_{1}\,a_{2}\,a_{3}\,a_{4}\,a_{5}\,b_{0}\,b_{1}\,a_{7}\,a_{6}\,b_{7}\,b_{6}\,a_{11}\,a_{10}\,b_{4}\,b_{5}\,a_{0}\,a_{12}\,b_{3}\,b_{2}\,a_{9}\,a_{8}\,b_{8}\,b_{9}\,b_{10}$\\
$b_{11}$&$a_{12}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,a_{0}\,a_{1}\,a_{2}\,b_{9}\,b_{10}\,a_{4}\,a_{3}\,b_{12}\,b_{0}\,a_{5}\,a_{6}\,a_{7}\,b_{1}\,b_{2}\,b_{3}\,b_{4}\,b_{5}\,b_{6}\,b_{7}\,b_{8}\,a_{8}\,a_{9}\,a_{10}\,a_{11}$\\
$a_{4}$&$a_{10}$&$\textcolor{matchtwo}{b_{10}\,b_{11}}\,a_{1}\,a_{0}\,a_{12}\,b_{3}\,b_{4}\,b_{5}\,b_{6}\,a_{11}\,a_{10}\,a_{9}\,b_{2}\,b_{1}\,a_{7}\,a_{8}\,b_{8}\,b_{7}\,a_{6}\,a_{5}\,b_{0}\,b_{12}\,a_{3}\,a_{2}\,b_{9}\,b_{10}$\\
$a_{3}$&$b_{4}$&$\textcolor{matchtwo}{a_{11}\,a_{12}}\,a_{0}\,a_{1}\,a_{2}\,b_{9}\,b_{8}\,b_{7}\,b_{6}\,b_{5}\,b_{4}\,b_{3}\,b_{2}\,b_{1}\,b_{0}\,b_{12}\,b_{11}\,b_{10}\,a_{4}\,a_{5}\,a_{6}\,a_{7}\,a_{8}\,a_{9}\,a_{10}\,a_{11}$\\
\bottomrule
\end{tabular}
\caption{A Hamiltonian cycle of $H-v$ through $e$ or $f$ for one vertex $v$ of each orbit of $\tau$. The edge $e$ or $f$ is printed in orange.}
\end{table}
\ifnum\value{table}=3\relax\else
  \PackageError{graph-puzzles}{Check references to tab:deletioncycles}{}\fi

\section{Optimal arrays of the snark of order 58}\label{app:arrays}

We enumerate the optimal arrays of $G$. By
\citep[Theorem~2.11]{S15} and the argument of
Section~\ref{sec:verification}, the core of each of them is an
octagon, on which four uncovered edges alternate with four doubly
covered ones. The graph $G$ has $32$ octagons, $16$ in each of its
two blocks. It has an automorphism that exchanges $a_i$ with $a_i'$
and $b_i$ with $b_i'$ for all $i$, exchanges $u_3$ with $u_4$ and
$v_3$ with $v_4$, and fixes $u_1$ and $v_1$; this automorphism
exchanges the two blocks. It therefore suffices to consider the
octagons of the unprimed block.

Fix an octagon and a phase. No member of an optimal array can
contain all four doubly covered edges, since switching that member
along the octagon would cover every edge. Thus the eight occurrences
of the doubly covered edges split among the three members as
$2,3,3$. We choose the member containing two and one of the members
containing three. They share exactly one doubly covered edge and no
other edge. The required multiplicities determine the third member,
which we test for being a perfect matching. The two choices of the
member containing three count each array twice.

A computer enumeration over the $5\,016$ perfect matchings of $G$ shows
that seven of the sixteen octagons of the unprimed block are cores of
optimal arrays of both phases and that the other nine are cores of no
optimal array.
Table~\hyperlink{gp:tab:corecounts}{4} lists the seven octagons and
gives, for each of them, the numbers $n_0$ and $n_1$ of optimal arrays
of the two phases. By the criterion of Section~\ref{sec:completion},
every optimal array of $G$ extends to a Fulkerson cover. In total $G$
has $3\,080$ optimal arrays.

\begin{table}[htbp]
\hypertarget{gp:tab:corecounts}{}%
\raggedright
\fontsize{10}{14}\selectfont
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrr@{}}
\toprule
Octagon in cyclic order & $n_0$ & $n_1$ \\
\midrule
$a_{0}\,b_{5}\,b_{6}\,b_{7}\,b_{8}\,b_{9}\,a_{2}\,a_{1}$ & $44$ & $88$ \\
$b_{0}\,b_{1}\,a_{7}\,a_{6}\,a_{5}\,a_{4}\,a_{3}\,b_{12}$ & $88$ & $88$ \\
$b_{7}\,a_{6}\,a_{7}\,a_{8}\,a_{9}\,a_{10}\,a_{11}\,b_{6}$ & $88$ & $176$ \\
$b_{7}\,a_{6}\,a_{5}\,a_{4}\,a_{3}\,a_{2}\,b_{9}\,b_{8}$ & $176$ & $88$ \\
$b_{7}\,b_{8}\,a_{8}\,a_{9}\,a_{10}\,b_{4}\,b_{5}\,b_{6}$ & $88$ & $176$ \\
$a_{7}\,b_{1}\,b_{2}\,b_{3}\,b_{4}\,a_{10}\,a_{9}\,a_{8}$ & $88$ & $88$ \\
$a_{7}\,a_{6}\,a_{5}\,a_{4}\,b_{10}\,b_{9}\,b_{8}\,a_{8}$ & $88$ & $176$ \\
\bottomrule
\end{tabular}
\caption{The seven octagons of $H^\circ$ that are cores of optimal arrays of $G$. The number $n_0$ counts the arrays that leave the first, third, fifth and seventh edges of the cycle uncovered, and $n_1$ those that leave the other four uncovered.}
\end{table}
\ifnum\value{table}=4\relax\else
  \PackageError{graph-puzzles}{Check references to tab:corecounts}{}\fi

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup

\begin{thebibliography}{KMNS26}
\bibitem[CS10]{CS10}%
  Miroslav Chladn\'y and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/304}{\emph{Factorisation of snarks}}.
  Electron. J. Combin. \textbf{17}(1) (2010), R32.
\bibitem[FV09]{FV09}%
  Jean-Luc Fouquet and Jean-Marie Vanherpe.
  \href{https://arxiv.org/abs/0904.1296}{\emph{On the perfect matching index of bridgeless cubic graphs}}.
  Preprint, arXiv:0904.1296 (2009).
\bibitem[GZ18]{GZ18}%
  Jan Goedgebeur and Carol T. Zamfirescu.
  \href{https://doi.org/10.26493/1855-3974.1176.9b7}{\emph{On hypohamiltonian snarks and a theorem of Fiorini}}.
  Ars Math. Contemp. \textbf{14}(2) (2018), 227--249.
\bibitem[KMNS24]{KMNS24}%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/12333}{\emph{Cubic graphs with colouring defect 3}}.
  Electron. J. Combin. \textbf{31}(2) (2024), P2.6.
\bibitem[KMNS25]{KMNS25}%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1002/jgt.23231}{\emph{Berge's conjecture for cubic graphs with small colouring defect}}.
  J.~Graph Theory \textbf{109}(3) (2025), 387--396.
\bibitem[KMNS26]{KMNS26}%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.26493/1855-3974.3291.a20}{\emph{Regular colouring defect of a cubic graph and the conjectures of Fan--Raspaud and Fulkerson}}.
  Ars Math. Contemp. \textbf{26}(2) (2026), P2.02.
\bibitem[MRS22]{MRS22}%
  J\'an Maz\'ak, Jozef Rajn\'ik and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/10917}{\emph{Morphology of small snarks}}.
  Electron. J. Combin. \textbf{29}(4) (2022), P4.30.
\bibitem[MS19]{MS19}%
  Edita M\'a\v{c}ajov\'a and Martin \v{S}koviera.
  \href{https://www.iam.fmph.uniba.sk/amuc/ojs/index.php/amuc/article/view/1313}{\emph{Permutation snarks of order $2\pmod 8$}}.
  Acta Math. Univ. Comenian. \textbf{88}(3) (2019), 929--934.
\bibitem[MS25]{MS25}%
  Edita M\'a\v{c}ajov\'a and Martin \v{S}koviera.
  \href{https://doi.org/10.1016/j.procs.2025.10.294}{\emph{Are there any permutation snarks on $6\pmod 8$ vertices?}}
  Procedia Comput. Sci. \textbf{273} (2025), 163--168.
\bibitem[S98]{S98}%
  Eckhard Steffen.
  \href{https://doi.org/10.1016/S0012-365X(97)00255-0}{\emph{Classifications and characterizations of snarks}}.
  Discrete Math. \textbf{188}(1--3) (1998), 183--203.
\bibitem[S15]{S15}%
  Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.21798}{\emph{1-factor and cycle covers of cubic graphs}}.
  J.~Graph Theory \textbf{78}(3) (2015), 195--206.
\bibitem[U26]{U26}%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2610.00370}{\emph{Graph Puzzles IV.1-preview: Factorisations of hypohamiltonian and permutation snarks}}.
  Hexagon preprint 2610.00370 (2026).
\bibitem[U26H]{U26H}%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.00727}{\emph{Graph Puzzles IV.3-preview: Unrealisable colour sets of cubic 6-poles and non-removable hexagons in snarks}}.
  Hexagon preprint 2612.00727 (2026).
\bibitem[U26M]{U26M}%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.00832}{\emph{Graph Puzzles IV.2-preview: Four perfect matchings for snarks with a $2$-circuit $2$-factor}}.
  Hexagon preprint 2612.00832 (2026).
\bibitem[U26O]{U26O}%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04263}{\emph{Graph Puzzles III.3-preview: Oriented five-cycle double covers of snarks with colouring defect three}}.
  Hexagon preprint 2612.04263 (2026).
\end{thebibliography}
\end{document}